\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,color}
\definecolor{curveink}{gray}{.08}
\definecolor{gridink}{gray}{0.82}
\usepackage{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{
 pdftitle={Rounding losses in discrete projection inequalities},
 pdfauthor={Kevin Cui},
 pdfsubject={Extremal combinatorics and discrete geometry},
 pdfkeywords={coordinate projections, fractional edge covers, maximum join size, integer rounding},
 pdflang={en-US},pdfdisplaydoctitle=true
}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\ind}{\mathbf 1}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newcommand{\gap}{\gamma}
\DeclareMathOperator{\dist}{dist}
\newcommand{\doilink}[2]{\href{https://doi.org/#1}{#2}}
\title[Rounding losses in discrete projection inequalities]{Rounding losses in discrete projection inequalities}
\author{Kevin Cui}
\date{December 28, 2026}
\begin{document}

\begin{abstract}
Let \(M(Q)\) be the largest size of a set whose projections onto the
edges of an \(r\)-uniform hypergraph on \(v\) vertices each have size
at most \(Q\).  If the incidence matrix has full column rank and there is a
fractional perfect matching positive on every edge, we determine
\(Q^{v/r}-M(Q)\) with relative error \(O(Q^{-c})\) for some \(c>0\).
There can be \(r-1\) rounding scales.  For complete hypergraphs
we identify the zeros of the higher corrections with the indices
of block designs and determine the least eventual periods.
We also give exact formulas on both sides of a cube in four dimensions
and a piecewise polynomial correction for every graph.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Any three columns of a four-column table display at most \(Q\)
distinct triples.  What is the largest possible number \(M(Q)\)
of distinct rows?  Loomis--Whitney \cite{LW} gives \(Q^{4/3}\),
attained by a cube at \(Q=b^3\).  Decreasing the budget by one
removes at least four lines from the cube.  How should they meet?
Can using more symbols help?  For all sufficiently large \(b\)
we will prove
\begin{equation}\label{eq:tetra}
 M(b^3-s)=b^4-4bs+2s^2+1\qquad(1\le s\le b).
\end{equation}
Beyond this interval a second effect persists.  Whenever \(s/b\to u>0\),
\begin{equation}\label{eq:saw}
 \frac{b^4-M(b^3-s)}{b^2}
        \longrightarrow 2u+2\{u\}(1-\{u\}),
\end{equation}
where \(\{u\}\) is the fractional part of \(u\).
Above a cube, for some \(\eta>0\), all large \(b\) and
\(1\le s\le\eta b^2\), we obtain
\begin{equation}\label{eq:gainintro}
 M(b^3+s)-b^4
   =\max_{\substack{l_1+\cdots+l_h=2s\\l_i\in\Z_{>0}}}
               \sum_{i=1}^h\min\{s,\floor{l_i^2/4}\}.
\end{equation}
The maximum is over all integer partitions of \(2s\).
It equals \(a^3\) at \(s=a^2\), with three formulas between
consecutive squares (Theorem~\ref{thm:tetraplus}).

\begin{figure}[!ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(432,86)
\footnotesize
\put(21,15){%
 \begin{picture}(180,64)
 \color{gridink}\linethickness{0.35pt}
 \multiput(0,25)(0,25){2}{\line(1,0){180}}
 \multiput(60,0)(60,0){3}{\line(0,1){55}}
 \color{black}\linethickness{0.5pt}
 \put(0,0){\line(1,0){180}}\put(0,0){\line(0,1){55}}
 \put(-5,25){\makebox(0,0)[r]{\(\frac14\)}}
 \put(-5,50){\makebox(0,0)[r]{\(\frac12\)}}
 \put(0,-9){\makebox(0,0){0}}\put(60,-9){\makebox(0,0){1}}
 \put(120,-9){\makebox(0,0){2}}\put(180,-9){\makebox(0,0){3}}
 \put(90,65){\makebox(0,0){Below the cube, \(u=s/b\)}}
 \color{curveink}\linethickness{1.05pt}
 \qbezier(0,0)(30,100)(60,0)
 \qbezier(60,0)(90,100)(120,0)
 \qbezier(120,0)(150,100)(180,0)
 \end{picture}}
\put(241,15){%
 \begin{picture}(180,64)
 \color{gridink}\linethickness{0.35pt}
 \multiput(0,25)(0,25){2}{\line(1,0){180}}
 \multiput(45,0)(45,0){4}{\line(0,1){55}}
 \color{black}\linethickness{0.5pt}
 \put(0,0){\line(1,0){180}}\put(0,0){\line(0,1){55}}
 \put(-5,25){\makebox(0,0)[r]{\(\frac14\)}}
 \put(-5,50){\makebox(0,0)[r]{\(\frac12\)}}
 \put(0,-9){\makebox(0,0){0}}\put(45,-9){\makebox(0,0){\(\frac14\)}}
 \put(90,-9){\makebox(0,0){\(\frac12\)}}\put(135,-9){\makebox(0,0){\(\frac34\)}}
 \put(180,-9){\makebox(0,0){1}}
 \put(90,65){\makebox(0,0){Above the cube, \(x=\{\sqrt s\}\)}}
 \color{black}\linethickness{1pt}
 \qbezier[36](0,0)(45,75)(90,50)
 \qbezier[36](90,50)(135,75)(180,0)
 \color{curveink}\linethickness{1.05pt}
 \qbezier(0,0)(22.5,37.5)(45,25)
 \qbezier(45,25)(67.5,37.5)(90,25)
 \qbezier(90,25)(112.5,37.5)(135,25)
 \qbezier(135,25)(157.5,37.5)(180,0)
 \end{picture}}
\end{picture}
\caption{Left, the limit in \eqref{eq:saw} minus \(2u\).
Right, the leading loss in \eqref{eq:smallwave} with two
exterior directions (solid) or one (dotted).}

\label{fig:both}
\end{figure}

\subsection{The general problem}
For a finite simple \(r\)-uniform hypergraph \(\mathcal H=(V,E)\)
with \(v\) vertices and \(m\) edges, \(r\ge2\), define
\[
 M_{\mathcal H}(Q)=\max\big\{\abs\A:\A\subseteq[Q]^V,\ 
                    \abs{\pi_e\A}\le Q\ \text{for all }e\in E\big\}.
\]
Here \(Q\) is a positive integer, \([Q]=\{1,\ldots,Q\}\), and
\(\pi_e\) is projection onto \(e\).  The alphabet bound matters
only at isolated vertices.  Write \(P\) for the edge-by-vertex
incidence matrix.  Our main hypothesis is
\begin{equation}\label{eq:balance}
   \operatorname{rank}_{\R}P=v,\qquad
        P^\top w=\mathbf1\quad\text{for some }w\in\R^E_{>0}.
\end{equation}
It holds, for example, for all \(r\)-subsets of a set of size
\(v>r\).  The weighted projection inequality gives
\(M_{\mathcal H}(Q)\le Q^{v/r}\), with equality at \(r\)-th powers.

For \(1\le k\le r\), let \(\sigma_k\) be the fractional cost of
covering the edges by \(k\)-sets,
\[
  \sigma_k=\min\left\{\sum_{\abs J=k}u_J:\ 
  u_J\ge0,\quad\sum_{\substack{J\subseteq e\\\abs J=k}}u_J\ge1
                                               \quad(e\in E)\right\}.
\]
In particular \(\sigma_1=v/r\) under \eqref{eq:balance}, and
\(\sigma_r=m\).

\begin{theorem}\label{thm:main}
Assume \eqref{eq:balance} and \(v>0\).
Let \(b\) be the nearest integer to \(Q^{1/r}\), \(s=b^r-Q\)
and \(s_+=\max(s,0)\).  For a constant \(c=c(\mathcal H)>0\),
uniformly as \(Q\to\infty\),
\begin{equation}\label{eq:main}
\begin{aligned}
 Q^{v/r}-M_{\mathcal H}(Q)
   &= b^{v-1}\Gamma_1(s/b^{r-1})
      +\sum_{k=2}^{r-1} b^{v-k}\Gamma_k(s_+/b^{r-k})\\
   &\hspace{22mm}{}+O_{\mathcal H}\big(\abs s b^{v-r-c}\big).
\end{aligned}
\end{equation}
The sum of the displayed main terms is comparable to
\(\abs s b^{v-r}\).  The nonnegative functions \(\Gamma_k\)
defined in \eqref{eq:gamma} are Lipschitz and semialgebraic on
compact intervals.  The first has period \(r\) and zero set
\(r\Z\).  Each subsequent function on \([0,\infty)\) is
eventually periodic with an integer period.  For every \(k<r\),
\[
            \Gamma_k(u)=(\sigma_{k+1}-\sigma_k)u+o(u)
                                      \qquad(u\downarrow0).
\]
\end{theorem}

The estimate is relative even one unit from a power.  The terms
describe different ranges of \(s\), and the error may exceed
individual smaller terms.  All \(r-1\) scales occur already for
the \(r+1\) coordinate hyperplanes.

\subsection{The arithmetic of the correction}
For the complete \(r\)-uniform hypergraph on \(v>r\) vertices,
let \(2\le k<r\).  Theorem~\ref{thm:design} shows that
\(\Gamma_k(\lambda)=0\) exactly when one can choose a multiset
of \((v-k)\)-sets covering each \((v-r)\)-set exactly \(\lambda\)
times.  The least eventual period follows from divisibility.
For \(v=16,r=14,k=10\) the period is one, yet the only nonnegative
integer with a positive correction is \(\lambda=1\).  For another choice of
parameters, the value at one detects the existence of a projective
plane of prescribed order.

\subsection{Method and further results}
In \([b]^V\), forbidding a pattern on \(k\) coordinates removes
\(b^{r-k}\) patterns from each incident projection.  To forbid a
fraction of this amount, one can restrict the remaining coordinates.
Lemma~\ref{lem:combine} shows that one partially filled box per
\(k\)-set suffices in the limiting problem.  Theorem~\ref{thm:cyl}
separates patterns of large conditional probability from overlaps
on many edges.  A stability argument and an estimate for thin
slices then allow the alphabet to vary.

At fixed offsets the count is eventually polynomial
(Corollary~\ref{cor:poly}).  Just above a power we bound the gain
over the cube by a projection inequality for its exterior
(Theorem~\ref{thm:outside}).  The new patterns in \eqref{eq:gainintro} can be realized in
just two directions.  Below a power we derive \eqref{eq:tetra}
from a matching theorem for unions of lines (Section~\ref{sec:lines}).
Sections~\ref{sec:clique}--\ref{sec:graphphase} treat graphs,
including an exact formula for complete graphs at every budget and
the interpretation of the loss in terms of affine families.

Sections~\ref{sec:types}--\ref{sec:sharper} also give a bounded
description of graph extremizers, exact formulas around squares,
and the sharp order of the graph remainder.

\subsection{Earlier work}
The inequalities of Loomis and Whitney \cite{LW}, Bollob\'as and
Thomason \cite{BT}, and Chung, Graham, Frankl and Shearer \cite{CFGS}
give projection bounds through products and entropy.  We use the
weighted stability theorem of Ellis, Friedgut, Kindler and
Yehudayoff \cite[Theorem~4]{EFKY}.  Lev and Rudnev \cite{LR}
minimize the sum of the sizes of the coordinate hyperplane
projections for a prescribed set size.  Here the constraints on
the projections hold separately.

For each \(e\) take a relation \(R_e\subseteq[Q]^e\) of size at
most \(Q\).  All tuples satisfying all the relations form their
natural join.  Taking \(R_e=\pi_e\A\) shows that our extremum is
also the largest possible join size.  Atserias, Grohe and Marx
\cite[Theorem~10 and Lemma~13]{AGM} give the fractional bound
and an exact result at \(Q=2\).  For graphs the latter reads
\(M_G(2)=2^{\alpha(G)}\), with \(\alpha(G)\) the independence
number.  We obtain an identity at every \(Q=a(a+1)\).

For complete graphs the rows are cliques meeting every class of
a multipartite graph, one class per coordinate.  Frankl, F\"uredi
and Kalai \cite{FFK} characterize face counts of colored complexes
aggregated by dimension.  Frohmader \cite{Froh} characterizes
the flag \(f\)-vectors of three-colored complexes, allowing
different edge counts for the three pairs of colors.  This
already determines the three-coordinate extremum.  Our formula
uses equal pair budgets and applies to any number of colors.

\section{The cost of a missing pattern}\label{sec:cost}

Let \(\mathcal H=(V,E)\) be an \(r\)-uniform hypergraph on \(v\)
vertices with \(m\) edges, \(r\ge2\).  Write
\(\mathcal J_k=\{J\subseteq V:\abs J=k,\ J\subseteq e
\text{ for some }e\in E\}\), and \(E_J=\{e\in E:J\subseteq e\}\).
For \(1\le k<r\) and \(J\in\mathcal J_k\), the \emph{link} at \(J\)
has edges \(e\setminus J\) for \(e\in E_J\).  A pattern is one
assignment of values to the coordinates of \(J\).
The point of the next lemma is that many patterns on the same \(J\)
can be treated as a single partial pattern and a number of full ones.

\subsection{Compression}\label{subsec:compression}
We use the convention \([0]=\varnothing\).  Compressing a family in
coordinate \(i\) replaces the \(i\)-th coordinates in each fiber by
an initial interval of the same cardinality.  This preserves the
size of the family.  A projection omitting \(i\) does not change.
In a projection containing \(i\), a fiber in direction \(i\)
becomes a union of initial intervals.  Its size is now the
maximum of their lengths.  Its
previous size was at least this large.  Moreover, compression in a
new coordinate preserves downward closure in every previously
compressed coordinate, by inclusion of the corresponding fibers.
Thus an extremizer can be taken to be a down-set.  Every projection
of a down-set is a down-set.

\subsection{A box on a link}
For \(y\in[0,1]^{E_J}\), put
\begin{equation}\label{eq:link}
 B_J(y)=\max\left\{\prod_{i\notin J}x_i:
       0\le x_i\le1,\quad\prod_{i\in e\setminus J}x_i\le y_e
                                      \quad(e\in E_J)\right\}.
\end{equation}
If a subset of a finite product has relative projection sizes at
most \(y_e\) on this link, its relative size is at most \(B_J(y)\).
Indeed, the projection inequality for a fractional cover follows
by the chain rule for entropy applied to a uniform point of the set
\cite{AGM,BT,CFGS}.  In any coordinate order, the entropy of each
projection dominates the sum of the conditional entropy increments
at its coordinates.  Multiply by nonnegative weights covering each
coordinate with total weight one, sum, and subtract the corresponding
logarithms of the ambient sizes.  We may include singletons of
relative size one.  Optimizing the bound gives \eqref{eq:link} by
linear programming duality, with variables \(-\log x_i\).
Equivalently,
\begin{equation}\label{eq:pack}
 B_J(y)=\min_{w\ge0}\prod_{e\in E_J}y_e^{w_e},
 \qquad \sum_{e\in E_J:\ i\in e}w_e\le1\quad(i\notin J).
\end{equation}
Omit factors of weight zero.  A zero bound makes \(B_J=0\).  Boxes attain \eqref{eq:link} on
continuous unit intervals.  Rounding the side lengths down on
\([b]\) costs at most \(v/b\) in relative size.

For a real vector \(z=(z_e:e\in E_J)\) define
\begin{equation}\label{eq:charge}
  L=\left\lceil\max_e z_e\right\rceil,\qquad
  D_J(z)=L-B_J\big((\min\{1,L-z_e\})_e\big).
\end{equation}
It satisfies
\[
 \max_e z_e\le D_J(z)\le \left\lceil\max_e z_e\right\rceil,\qquad
 D_J(z+n\mathbf1)=D_J(z)+n\quad(n\in\Z).
\]
The first inequality uses \(B_J(y)\le\min_e y_e\).
These functions are continuous, nondecreasing and \(1\)-Lipschitz
in the \(\ell^1\) norm.  For \(B_J\), reducing one bound from
\(p\) to \(p'<p\) can be accommodated by scaling one side on that
edge by \(p'/p\).  The volume decreases by at most \(p-p'\).
For \(D_J\), use this on each interval with constant \(L\).  At a
change in \(L\), the box volume changes from zero to one.

\begin{lemma}[Combining patterns]\label{lem:combine}
For \(z\ge0\), \(D_J(z)\) is the least total excluded volume on
finitely many copies of the unit cube, with a box retained on each,
such that the missing projection volumes sum to at least \(z_e\)
on each link edge.  It is the minimum of
\[
      l+1-\prod_{i\notin J}x_i,\qquad
      l\in\Z_{\ge0},\quad 0\le x_i\le1,\quad
      l+1-\prod_{i\in e\setminus J}x_i\ge z_e\quad(e\in E_J).
\]
The lower bound holds for arbitrary subsets of finite products
using normalized counts.  In particular \(D_J\) is subadditive.
\end{lemma}

\begin{proof}
In the finite case, \eqref{eq:link} replaces each surviving set
by a box of the same relative volume whose projections are no larger.

A box of volume
\(h\in(0,1)\) has side lengths \(h^{u_i}\) with \(u_i\ge0\) and
\(\sum_i u_i=1\).  Take two such boxes with volumes \(h_1,h_2\)
and exponent vectors \(u^1,u^2\).  On a particular link edge let
\(p_j=\sum_{i\in e\setminus J}u^j_i\in[0,1]\).

If \(h=h_1+h_2\le1\), use one box of volume \(h\) with exponent
vector \(\sum_j(h_j/h)u^j\) and one empty box.  The sum of the
two projection volumes does not increase, since
\[
           h^{\sum_j(h_j/h)p_j}\le
           \sum_j(h_j/h)h^{p_j}\le \sum_j h_j^{p_j}.
\]
If \(h_1+h_2>1\), put \(d_j=1-h_j\), \(d=d_1+d_2\).
Use one full box and one of volume \(1-d\) with exponent vector
\(\sum_j(d_j/d)u^j\).  The required inequality now reads
\[
  1-(1-d)^{\sum_j(d_j/d)p_j}
  \ \ge\ \sum_j(d_j/d)\big(1-(1-d)^{p_j}\big)
  \ \ge\ \sum_j\big(1-(1-d_j)^{p_j}\big).
\]
The function \(1-(1-d)^p\) is concave in \(p\) and convex in \(d\)
for \(0\le p,d\le1\).  Both replacements work on all link edges
at once.

Each step removes a partial box.  Discard full boxes at the end.
The remaining copies are empty except for at most one partial box,
giving the minimum in the statement.  For \(L>0\), taking
\(l=L-1\) gives \eqref{eq:charge}, and larger \(l\) cannot improve
it.  The zero vector costs zero.  Concatenating two lists proves
subadditivity on nonnegative vectors, and integer translations
extend it to all real vectors.
\end{proof}

\subsection{Allocating the deficits}
For \(1\le k<r\) and \(\lambda\ge0\), set
\begin{equation}\label{eq:C}
 C_k(\lambda)=
 \min\left\{\sum_{J\in\mathcal J_k}D_J(z_J):
 z_{Je}\ge0,\quad\sum_{\substack{J\subseteq e\\\abs J=k}}z_{Je}
                                   =\lambda\quad(e\in E)\right\}.
\end{equation}
Here \(z_J=(z_{Je}:e\in E_J)\).  Inequalities \(\ge\lambda\) give
the same minimum by monotonicity.  For \(k=1\) we also need
\(C_1^\pm(\lambda)\), given by the same formula with real variables
of either sign and \(\lambda\in\R\).  The signed minimum will be
used only under \eqref{eq:balance}.  Write
\begin{equation}\label{eq:gamma}
 \Gamma_1(\lambda)=C_1^\pm(\lambda)-\sigma_1\lambda,\qquad
 \Gamma_k(\lambda)=C_k(\lambda)-\sigma_k\lambda\quad(2\le k<r).
\end{equation}

\begin{prop}\label{prop:profiles}
For \(1\le k<r\), the nonnegative allocation has the bounds
\begin{equation}\label{eq:sandwich}
 \sigma_k\lambda\le C_k(\lambda)\le
 \min\big\{\sigma_k\lambda+\abs{\mathcal J_k},\
                         \sigma_{k+1}\lambda\big\}.
\end{equation}
It satisfies \(C_k(\lambda)=\sigma_{k+1}\lambda+O(\lambda^2)\)
at \(0+\), and \(C_k(\lambda)-\sigma_k\lambda\) is eventually
periodic with an integer period.  All these functions are Lipschitz
and semialgebraic on compact intervals.
\end{prop}

\begin{proof}
The maxima \(\max_e z_{Je}\) give a fractional \(k\)-cover of
demand \(\lambda\), giving the lower bound.  Rounding up the
entries of an optimal cover gives the first upper bound.
A mass \(u\) assigned to a \((k+1)\)-set \(J\cup\{j\}\)
costs at most \(u\) at \(J\).  Take \(\floor u\) empty
copies, then shorten just side \(j\) by \(u-\floor u\).
Combining the charges proves the other upper bound.

For small \(\lambda\), every term of an optimum costs \(O(\lambda)\).
Write the corresponding side lengths as \(1-y_{Ji}\).
There are no empty copies and each \(y_{Ji}=O(\lambda)\).
The numbers \(y_{Ji}\), charged to \(J\cup\{i\}\) and added there,
cover demand \(\lambda\) because
\(1-\prod(1-y_{Ji})\le\sum y_{Ji}\) on each link edge.
Their total is \(C_k(\lambda)+O(\lambda^2)\).

To see periodicity, use the integer variables \(l_J\) of
Lemma~\ref{lem:combine}.  Let \(A\) be the matrix with entries
\(\ind_{\{J\subseteq e\}}\), with rows indexed by \(e\).
Write an optimal solution with slack \(s\ge0\) as
\[
           Al+p=\lambda\mathbf1+s,\qquad
           p_e=\sum_{J\subseteq e,\ \abs J=k}
                    \left(1-\prod_{i\in e\setminus J}x_{Ji}\right).
\]
The partial contributions \(p_e\) are bounded.
Let \(q\) clear the denominators of all vertices of the bounded
optimal face
\[
       \{(w,h)\ge0: Aw=\mathbf1+h,\quad\textstyle\sum_J w_J=\sigma_k\}.
\]
Adding \(q(w,h)\) from any such vertex gives
\(C_k(\lambda+q)\le C_k(\lambda)+q\sigma_k\).
For all sufficiently large demands the reverse subtraction is
possible from an optimum.  Otherwise choose a sequence of failing
optima with demands tending to infinity.  By \eqref{eq:sandwich},
\((l,s)/\lambda\) has a subsequential limit in the displayed face.
This limit is a convex combination of vertices.  For a vertex with
positive coefficient, every positive entry of \(q(w,h)\) is
eventually dominated by the corresponding entry of \((l,s)\).
Subtracting leaves a feasible solution with unchanged partial
boxes, a contradiction.

Lipschitz continuity follows by adding demand on one incidence
per edge and using the Lipschitz bound for \(D_J\).  On bounded
intervals the integer parts are bounded, so the descriptions use
finite systems of polynomial inequalities and optimization over
compact sets.  Semialgebraicity follows by real quantifier elimination \cite{BCR}.
\end{proof}

\subsection{Why the first scale is signed}
Recall the incidence matrix \(P\).  Assume
\eqref{eq:balance}, so \(P^\top w=\mathbf1\) for \(w>0\)
and \(P\) has full column rank.  Thus \(\sum_e w_e=v/r=\sigma_1\).
For each vertex \(i\) there is an edge containing \(i\) but not
\(j\), for every \(j\ne i\).  Indeed, inclusion of one incidence
column in another forces equality by positivity of \(w\), contrary
to full rank.

Let \(\nu_i\) be the maximum total weight of a fractional matching
on the link at \(i\), the packing in \eqref{eq:pack}.  We have
\(\nu_i>1\), since no coordinate belongs to every edge of the
link.  In particular the constant weight \(1/(\abs{E_i}-1)\)
on the link edges is feasible.  Put \(\nu=\min_i\nu_i\), where
we write \(i\) for \(\{i\}\) in subscripts.

\begin{prop}\label{prop:signed}
The signed minimum is attained, is Lipschitz, and is semialgebraic
on compact intervals.  For bounded \(\lambda\), uniformly in all
sufficiently large integers \(D\),
\begin{equation}\label{eq:shift}
   C_1(\lambda+rD)=vD+C_1^\pm(\lambda).
\end{equation}
The function \(\Gamma_1\) has period \(r\), vanishes precisely on
\(r\Z\), and satisfies \(\Gamma_1(\lambda)\asymp\dist(\lambda,r\Z)\).
As \(u\downarrow0\),
\begin{equation}\label{eq:firstends}
 C_1^\pm(u)=\sigma_2u+O(u^{\min(2,\nu)}),
            \qquad -C_1^\pm(-u)\asymp u^\nu .
\end{equation}
\end{prop}
\begin{proof}
Let \(h_i=\max_e z_{ie}\) and use equality in each edge constraint.
Then \(Ph\ge\lambda\mathbf1\), and
\begin{equation}\label{eq:budgetslack}
 \sum_iD_i(z_i)-\sigma_1\lambda
  =\sum_i\big(D_i(z_i)-h_i\big)
        +\sum_e w_e\big((Ph)_e-\lambda\big).
\end{equation}
All terms are nonnegative.  A bound on the left bounds
\(Ph-\lambda\mathbf1\), hence \(h-(\lambda/r)\mathbf1\) by full
rank.  Each \(h_i-z_{ie}\) is at most the corresponding edge slack.
This proves compactness of sublevel sets.  The constant allocation
\(z_{ie}=\lambda/r\) gives a uniform upper bound on the left.
Thus optimizers are bounded on compact intervals, and integer
translation proves \eqref{eq:shift} and periodicity.  The preceding
Lipschitz and semialgebraicity arguments apply as well.

At equality in \eqref{eq:budgetslack} every \(z_{ie}\) equals
\(\lambda/r\).  For a constant vector \(y\mathbf1\) the value
of \(B_i\) is \(y^{\nu_i}\), by \eqref{eq:pack}.  Hence
\(D_i(h\mathbf1)>h\) for noninteger \(h\), proving the zero set.
For \(\lambda=\pm u\) small, the left side at the optimum is
\(O(u)\) by Lipschitz continuity.  The same slack argument gives
\(z_{ie}=O(u)\).  If \(h_i\ge0\), replacing negative entries by
zero preserves the cost.  If \(h_i<0\), the cost is bounded below
by \(-O(u^{\nu_i})\) by \eqref{eq:pack}.
For \(\lambda=u\) this truncation and Proposition~\ref{prop:profiles}
give the first expansion.  For \(\lambda=-u\), put \(-u\)
on all incidences of a vertex attaining \(\nu\), and zero elsewhere.
The edge inequalities with right side \(-u\) hold and the cost is
\(-u^\nu\).  The matching lower bound follows from the individual
cost bounds.  Finally \(\sigma_2>\sigma_1\), since every pair has
total covering weight \(\sum_{e\supseteq J}w_e<1\).  Summing the
constraints of a fractional pair cover against \(w_e\) proves the
strict inequality.  The two expansions and compactness give the
claimed comparison.
\end{proof}

\section{Unions of rare cylinders}\label{sec:cylinders}

For the next estimate we drop both hypotheses in \eqref{eq:balance} and assume \(m\ge1\).  Choose \(X\) uniformly on \([b]^V\).  A cylinder on
\(e\) is an event \(A_e=\{X_e\in F_e\}\) determined by the
coordinates of \(e\).  For integers \(0\le s\le b^r\), define
\[
 \mathcal U_b(s)=
     \min_{\substack{F_e\subseteq[b]^e\\\abs{F_e}=s}}
                                 \Pr\left(\bigcup_e A_e\right).
\]
The largest feasible family \emph{inside} \([b]^V\) at budget
\(b^r-s\) has size \(b^v(1-\mathcal U_b(s))\).  This equality
follows by selecting \(s\) missing patterns from each projection
in one direction, and taking the complement of the union in the other.

\begin{theorem}\label{thm:cyl}
Let \(1\le k<r\), \(\lambda=s/b^{r-k}\), \(0<\lambda\le b/2\),
and \(\beta=1/(3m)\).  Then
\begin{equation}\label{eq:cyl}
 b^k\mathcal U_b(s)
     =C_k(\lambda)+O_{\mathcal H}\left(
              \lambda(\lambda/b)^\beta+(1+\lambda)^2/b\right).
\end{equation}
At \(k=r\) we have \(b^r\mathcal U_b(s)=ms+O_{\mathcal H}(s^2/b)\).
\end{theorem}

\begin{proof}
The last assertion follows from the union bound with pairwise
intersections subtracted, since two different \(r\)-sets have union
of size at least \(r+1\).  Suppose \(k<r\).

\smallskip
\noindent\emph{Construction.}
Choose an optimal allocation in \eqref{eq:C}.  For each \(J\)
use at most \(\lceil\lambda\rceil\) distinct values of \(X_J\)
to realize the empty and partial copies in Lemma~\ref{lem:combine}.
For an empty copy, forbid this entire pattern on every edge containing
\(J\).  For a partial copy, allow on each such edge only the projected
box from \eqref{eq:link}, with side lengths rounded down on \([b]\).
The excluded union has probability at most
\(b^{-k}(C_k(\lambda)+O_{\mathcal H}(1/b))\).
Each edge has received at least \(\lambda b^{-k}\) in the sum of
its forbidden fractions.  Between distinct \(J,J'\), any two
patterns overlap with probability at most \(b^{-k-1}\).
Fill any shortages on individual edges with arbitrary additional
forbidden tuples and trim any excess.  In the units of
\eqref{eq:cyl}, the added cost is \(O_{\mathcal H}((1+\lambda)^2/b)\).

\smallskip
\noindent\emph{Patterns with large conditional probability.}
Write \(\mu=s/b^r=\lambda b^{-k}\) and
\(\epsilon=(\lambda/b)^{1/3}\).  In any competing family, mark a
value \(u\in[b]^J\) if
\(\Pr(A_e\mid X_J=u)>\epsilon\) for some \(e\in E_J\).
There are at most \(m\lambda/\epsilon\) marked values per \(J\).
Let \(T_J\) be the event of a marked value there, and put
\(z_{Je}=b^k\Pr(T_J\cap A_e)\) for \(e\supseteq J\).
Conditioning on those values and using Lemma~\ref{lem:combine}
gives
\[
 b^k\Pr\left(T_J\cap\bigcup_{e\supseteq J}A_e\right)\ge D_J(z_J).
\]
Distinct \(T_J\)'s overlap with probability at most
\(m^2\lambda^2/(\epsilon^2 b^{k+1})=O_{\mathcal H}(\mu\epsilon)\).
If \(J\not\subseteq e\), at least one coordinate in \(J\) is still
uniform given \(X_e\), so
\(\Pr(T_J\cap A_e)\le\mu m\lambda/(\epsilon b)\).
Both errors are \(O_{\mathcal H}(\mu\epsilon)\).

\smallskip
\noindent\emph{The unmarked part.}
Outside all \(T_J\), let \(\mathcal S=\{e:A_e\text{ occurs}\}\).
We claim that the total probability of nonempty \(\mathcal S\)
with \(\abs{\bigcap\mathcal S}\le k\) is
\(O_{\mathcal H}(\mu\epsilon^{1/m})\).
Fix such a collection of \(l\ge2\) edges, set
\(I=\bigcap\mathcal S\) and condition on \(X_I\).
If \(\abs I<k\) then every conditional probability \(p_e\) of
the specified events is at most \(\mu b^{\abs I}\le\lambda/b\).
If \(\abs I=k\) we need consider only unmarked values there, so
\(p_e\le\epsilon\).  On the remaining independent coordinates no
variable occurs in all \(l\) events.  The generalized H\"older
inequality \cite{Finner} gives
\[
 \Pr\left(\bigcap_{e\in\mathcal S} A_e\ \middle|\ X_I\right)
    \le\prod_{e\in\mathcal S}p_e^{1/(l-1)}
    \le\epsilon^{1/m}\frac1l\sum_{e\in\mathcal S}p_e .
\]
In the second inequality we first extract the power
\(\epsilon^{1/(l-1)}\) and then use the arithmetic-geometric mean
inequality.  The bound concerns the edge events alone.  We impose
no conditioning on the remaining unmarked events.  Averaging over
\(X_I\) and summing over finitely many collections proves the claim.

Each other nonempty collection has at least \(k+1\) common coordinates.
For its unmarked mass \(p\), assign \(b^kp\) to some common
\((k+1)\)-set.  As in Proposition~\ref{prop:profiles}, this
increases the \(k\)-allocation cost by at most \(b^kp\), while
supplying that demand on every edge of the collection.
Together with the marked allocations this accounts for the full
demand on each edge up to
\(O_{\mathcal H}(\lambda\epsilon^{1/m})\).  Pay the shortfall on
one incidence per edge, using the Lipschitz property.
The total cost is at most
\(b^k\Pr(\bigcup_e A_e)+O_{\mathcal H}(\lambda\epsilon^{1/m})\).
This proves the lower bound.
\end{proof}

The same conclusion holds for unequal integer demands \(s_e\).
In \eqref{eq:C} replace the right side on edge \(e\) by
\(\lambda_e=s_e/b^{r-k}\) and use \(\lambda=\max_e\lambda_e\)
in the error and the range condition.  In the proof the common
demand was used only to bound probabilities, the number of marked
patterns and the number of copies.  These are all upper bounds,
and each shortfall is still filled on its own edge.  At \(k=r\)
the main term becomes \(\sum_e s_e\), with \(s=\max_e s_e\)
in the error.

\section{From a cube to arbitrary alphabets}\label{sec:asym}

Assume \eqref{eq:balance}.  Write \(t=Q^{1/r}\), let \(b\) be
the nearest integer to \(t\), and put
\[
       s=b^r-Q,\qquad \lambda_k=s/b^{r-k},\qquad
       \delta=\abs{b-t}.
\]
We allow \(s\) to have either sign.  In particular
\(\abs{\lambda_1}\asymp\delta\) and
\(\abs{\lambda_1}\le r/2+O(1/b)\).
The feasibility conditions allow symbols outside \([b]\), even for \(s>0\).
We first bound their contribution.

\subsection{Localization and a tail estimate}
Use coordinate compression as in Section~\ref{subsec:compression}.
Let \(\A\) be an optimal down-set, and write \(L_e=\pi_e\A\).
From now on implied constants may depend on \(\mathcal H\).

\begin{lemma}\label{lem:near}
For some \(0<\xi\le1\), uniformly in integers \(D\ge0\),
\begin{align}
 \abs{\A\mathbin{\triangle}[b]^V}&=O(\delta b^{v-1}),&
 \abs{L_e\mathbin{\triangle}[b]^e}&=O(\delta b^{r-1}),
                                         \label{eq:localization}\\
 \abs{\A\setminus[b+D]^V}
       &=O\big(b^{v-1}\delta^{1+\xi}(D+1)^{-\xi}\big).
                                         \label{eq:escape}
\end{align}
\end{lemma}

\begin{proof}
For \(s\le0\) use the cube \([b]^V\) as a construction.
For \(s>0\) delete \(s\) patterns on every edge of the cube.
At most \(msb^{v-r}\) tuples are lost.  The weighted projection
inequality gives the upper bound, so
\[
               (1-O(\delta/b))t^v\le\abs\A\le t^v .
\]
Apply the weighted uniform cover stability theorem
\cite[Theorem~4]{EFKY} with the positive weights \(w\) in
\eqref{eq:balance}.  Their product bound on the projection sizes
is at most \(t^v\).  For each ordered pair of distinct vertices
there is positive weight on edges containing the first but not the
second, as observed before Proposition~\ref{prop:signed}.
The cited theorem gives a Cartesian box of side cardinalities
\(n_i\) differing from \(\A\) in \(O(\delta b^{v-1})\) points.
Each side can be moved to the initial interval of its cardinality
without decreasing the intersection with a down-set.

Set \(u_i=\log(n_i/t)\).  The volume estimate gives
\(\sum_i u_i=O(\delta/b)\).  At least a \(1-O(\delta/b)\)
fraction of every projection of the box occurs, because this
fraction of the box belongs to \(\A\).
Hence \((Pu)_e\le O(\delta/b)\) for every \(e\).
The weighted sum of these quantities is \(\sum_i u_i\).
Positivity gives an absolute bound of the same order, and full
rank gives \(u_i=O(\delta/b)\).  Thus \(n_i=b+O(\delta)\).
Every missing pattern on an edge excludes \(b^{v-r}\) tuples of
the cube, and \(\abs s=O(\delta b^{r-1})\), proving
\eqref{eq:localization}.

Fix \(i\).  Since \(P^\top\) is onto and \(w\) is positive, there
are positive weights \(w^{(i)}\) satisfying
\[
            P^\top w^{(i)}=\mathbf1+\xi\mathbf e_i
\]
for a common sufficiently small \(\xi>0\).
In the slice \(x_i=b+h\), \(h\ge1\), every projection on
\(e\setminus\{i\}\) for \(e\ni i\) has size at most
\(O(\delta b^{r-1}/h)\), by monotonicity and
\eqref{eq:localization}.  On nonincident edges use \(Q=O(b^r)\).
The weights \(w^{(i)}\) cover each remaining coordinate exactly
once, so the projection inequality bounds this slice by
\(O(b^{v-1}(\delta/h)^{1+\xi})\).  Summing over \(h>D\) and \(i\)
gives \eqref{eq:escape}.
\end{proof}

\subsection{A first approximation}
Let \(\beta=1/(3m)\) as in Theorem~\ref{thm:cyl} and set
\(d=\beta\xi/4\).  We claim that
\begin{equation}\label{eq:coarse}
      M_{\mathcal H}(Q)=b^v-b^{v-1}C_1^\pm(\lambda_1)
                                   +O(b^{v-1-d}).
\end{equation}
To prove this, enlarge the cube to side \(n=b+D\), with
\(D=\lceil b^{\beta/4}\rceil\).  This side is at most \(Q\) for
large \(Q\).  The optimum inside the enlarged cube differs from the
unrestricted one by at most the tail \eqref{eq:escape}.
Its demand at scale one is
\[
      \lambda'=\frac{n^r-Q}{n^{r-1}}
                    =rD+\lambda_1+O(D^2/b).
\]
Apply Theorem~\ref{thm:cyl} with side \(n\), \(k=1\) and demand
\(\lambda'\).  The error in \eqref{eq:cyl} is
\(O(D(D/b)^\beta+D^2/b)=O(b^{-d})\).
By \eqref{eq:shift} and Lipschitz continuity,
\(C_1(\lambda')=vD+C_1^\pm(\lambda_1)+O(D^2/b)\).
Expanding \(n^v-n^{v-1}C_1(\lambda')\) cancels the term
\(vDb^{v-1}\), proving \eqref{eq:coarse}.  This cancellation
explains why signed allocations occur only at the first scale.

\subsection{Proof of Theorem~\ref{thm:main}}
The case \(s=0\) is exact by the cube construction.
Otherwise put \(R=\abs s b^{v-r}=b^{v-1}\abs{\lambda_1}\).
In replacing \(b^v\) by \(Q^{v/r}\), we use
\begin{equation}\label{eq:linearize}
       Q^{v/r}=b^v-\sigma_1 s b^{v-r}+O(R/b).
\end{equation}
Let \(h=d/2\).  All errors below are \(O(R b^{-c})\)
for some \(c=c(\mathcal H)>0\).  For example, one may take
\(c=h\min\{\beta,\xi,\nu-1\}\).

If \(\abs{\lambda_1}\ge b^{-h}\), \eqref{eq:coarse} suffices.
Indeed its error is \(O(Rb^{-h})\), and the remaining bounded
coefficients in \eqref{eq:main} contribute \(O(b^{v-2})\).

If \(-b^{-h}<\lambda_1<0\), then the whole cube is feasible.
The tail estimate with \(D=0\) bounds the excess above \(b^v\)
by \(O(R\abs{\lambda_1}^{\xi})\).  Use \eqref{eq:firstends}
and \eqref{eq:linearize} to conclude.

Suppose \(0<\lambda_1<b^{-h}\).  Take the first
\(k\in\{2,\ldots,r\}\) for which \(\lambda_k\ge b^{-h}\).
It exists since \(\lambda_r=s\ge1\), and
\(\lambda_k<b^{1-h}\).
By \eqref{eq:escape}, restricting the alphabet to \([b]\)
costs \(O(R b^{-h\xi})\).  Applying Theorem~\ref{thm:cyl} on
this cube yields, with \(C_r(u)=\sigma_ru=mu\),
\begin{equation}\label{eq:chosen}
      b^v-M_{\mathcal H}(Q)=b^{v-k}C_k(\lambda_k)+O(Rb^{-c}).
\end{equation}
Indeed for \(k<r\), after division by \(\lambda_k\), the two errors
in \eqref{eq:cyl} are
\(O(b^{-h\beta})\) and \(O(b^{-h}+b^{h-1})\).
For \(k=r\) the relative error is \(O(s/b)\).

To sum the contributions from different scales, note that
\(b^{v-j}\lambda_j=R\) for all \(j\).
For \(j<k\), Propositions~\ref{prop:profiles} and
\ref{prop:signed} give
\[
    b^{v-j}\Gamma_j(\lambda_j)
          =(\sigma_{j+1}-\sigma_j)R+O(Rb^{-c}).
\]
These terms sum to \((\sigma_k-\sigma_1)R+O(Rb^{-c})\).
The contributions from \(j>k\) are \(O(b^{v-k-1})=O(Rb^{h-1})\).
Combining with \eqref{eq:chosen} and \eqref{eq:linearize}
proves \eqref{eq:main}.  Its principal sum is comparable to \(R\).  The first term alone has this lower bound by
Proposition~\ref{prop:signed}, and all the others are nonnegative
and \(O(R)\).

\section{Distinct scales in complete hypergraphs}\label{sec:examples}

\subsection{All scales can occur}
Let \(\mathcal H=K_{r+1}^{(r)}\) consist of all \(r\)-subsets
of \(r+1\) vertices.  Then \(P\) is the all-ones matrix minus
the identity, up to a permutation.  Give every edge weight \(1/r\).
By counting and symmetry,
\begin{equation}\label{eq:valuesK}
             \sigma_k=\frac{\binom{r+1}{k}}{\binom r k}
                              =\frac{r+1}{r+1-k}.
\end{equation}
These numbers are strictly increasing.  Thus each
\(\Gamma_k\), \(k<r\), is positive just to the right of zero.
Between consecutive scales the leading coefficient has a simple form.
For \(2\le k\le r\), if \(b^{r-k}/s\to0\) and \(s/b^{r-k+1}\to0\), then
\begin{equation}\label{eq:between}
   \frac{Q^{v/r}-M_{\mathcal H}(Q)}{s b^{v-r}}
      \longrightarrow \sigma_k-\sigma_1,\qquad Q=b^r-s .
\end{equation}
The same assertion holds for \(k=r\) and fixed positive \(s\).
This follows from the small-argument slopes and boundedness in
\eqref{eq:main}.  For \(r\ge3\), even division by the distance to
the nearest perfect power does not give one limiting coefficient.

\begin{prop}\label{prop:complete}
For \(2\le k<r\) put \(d=r+1-k\).  If \(d\) divides \(r+1\), then
for every \(\lambda\ge0\)
\begin{equation}\label{eq:complete}
  C_k(\lambda)=\frac{r+1}{d}
       \left(\floor\lambda+1-(1-\{\lambda\})^{d/(d-1)}\right).
\end{equation}
\end{prop}
\begin{proof}
Each \(J\) belongs to \(d\) edges.  Its link consists of the
\(d\) complements of a vertex on a \(d\)-element set.
Let \(g(u)=\floor u+1-(1-\{u\})^{d/(d-1)}\).
To see that \(g\) is subadditive, observe that for two
fractional parts with fixed sum, the sum of the two values on
\([0,1]\) is minimized at an endpoint by concavity.
For \(0\le z_e\le1\), apply \eqref{eq:pack} with all weights
\(1/(d-1)\) and then the arithmetic-geometric mean inequality to get
\[
   D_J(z)\ge 1-\prod_{e\in E_J}(1-z_e)^{1/(d-1)}
              \ge\frac1d\sum_{e\in E_J}g(z_e).
\]
For general \(z\ge0\), take \(n=\floor{\max z_e}\), use the bound
on \((z-n\mathbf1)_+\), and note that
\(D_J(z)=n+D_J((z-n\mathbf1)_+)\).
Subadditivity on summing over \(J\) now gives the lower bound
\((r+1)g(\lambda)/d\).

Index the edges by their omitted vertices and partition these
vertices into groups of size \(d\).  For each group assign
demand \(\lambda\) on all its edges to the complementary \(k\)-set.
Each such charge is \(g(\lambda)\), attained by equal sides
\((1-\{\lambda\})^{1/(d-1)}\) on the partial copy.  This proves
\eqref{eq:complete}.
\end{proof}

For \(r=3\) and \(k=2\) this is \(C_2(u)=2u+2\{u\}(1-\{u\})\).
Together with \eqref{eq:testdesign} below this gives
\eqref{eq:saw}, with a corner at every positive integer.  The exponent in \eqref{eq:complete} need not
be integral.  A different source of fractional exponents occurs at
the first scale.  For \(K_v^{(r)}\), \(v>r\), the link packing
number is \((v-1)/(r-1)\) by symmetry.  The incidence columns are
independent, since subtracting rows differing by one vertex makes
any vector in the kernel constant.  Thus in \eqref{eq:firstends}
the exponent \(\nu\) can be any rational number strictly larger
than one.  For nonintegral \(\nu\), the first profile cannot be
polynomial on a one-sided neighborhood of the origin.

\subsection{Designs determine the zeros and the least period}
Let \(\mathcal H=K_v^{(r)}\), \(v>r\), and \(2\le k<r\).  For
fixed \(\lambda\ge0\), Theorem~\ref{thm:main} and the slopes at
zero give
\begin{equation}\label{eq:testdesign}
 \lim_{b\to\infty}
 \frac{b^v-M_{\mathcal H}(b^r-\floor{\lambda b^{r-k}})}{b^{v-k}}
      =\sigma_k\lambda+\Gamma_k(\lambda),\qquad
                 \sigma_k=\binom vk\big/\binom rk .
\end{equation}
Put \(t=v-r,\ l=v-k\).  Let \(Z_k\) consist of the indices
\(\lambda\ge0\) of \(t\)-designs on \(v\) points with block size
\(l\), allowing repeated blocks.  Thus every \(t\)-set must occur
in exactly \(\lambda\) blocks, and the empty design has index zero.

\begin{theorem}\label{thm:design}
For all \(\lambda\ge0\),
\(\Gamma_k(\lambda)\asymp_{v,r}\dist(\lambda,Z_k)\).
Its least positive eventual period is the least positive integer
\(D\) satisfying
\begin{equation}\label{eq:div}
       D\binom{v-i}{t-i}\big/\binom{l-i}{t-i}\in\Z
                                          \qquad(0\le i\le t).
\end{equation}
\end{theorem}

\begin{proof}
Give each edge weight \(w=1/\binom{v-k}{r-k}\).
For an optimal allocation put \(h_J=\max_e z_{Je}\) and
\(g=\Gamma_k(\lambda)\).  Counting incidences gives
\[
 g=\sum_J(D_J(z_J)-h_J)
             +w\sum_e\sum_{J\subseteq e,\ \abs J=k}(h_J-z_{Je}).
\]
Thus \(D_J(h_J\mathbf1)-h_J=O(g)\) by Lipschitz continuity.
By symmetry the link packing number is \((v-k)/(r-k)>1\).
Writing \(y=1-\{h_J\}\), the last difference is
\(y-y^{(v-k)/(r-k)}\), comparable to \(\dist(h_J,\Z)\).
Round \(h_J\) to \(n_J\).  On every edge the sum of the \(n_J\)
is \(\lambda+O(g)\).  If \(g\) is small enough these integer
sums all coincide.  Taking \(n_J\) copies of the block \(V\setminus J\)
gives a design of that index, since \(J\subseteq e\) exactly when
\(V\setminus e\subseteq V\setminus J\).
Conversely such a design gives zero loss by assigning its integer
multiplicities on each incidence.  All multiples of \(q=\binom rk\)
are indices, by taking every block equally often.  This proves
the comparison also for larger \(g\), using Lipschitz continuity.

Counting blocks through an \(i\)-set shows \(Z_k\subseteq D\Z\).
For \(t\ge k\) we have \(D=q\).  Indeed the ratios in
\eqref{eq:div} are \(\binom{v-i}{k}/q\) before multiplication
by \(D\), and the \(k\)-th finite difference of the numerators
is \(\pm1\).  For \(t<k\), the integral design theorem
\cite{GJ} (see \cite[Theorem~3]{Wilson}) gives a solution
in signed integer block multiplicities at every multiple of \(D\),
since \(t\le l\le v-t\).  In each such residue class modulo \(q\),
adding copies of all blocks makes the multiplicities nonnegative.
Thus every sufficiently large multiple of \(D\) lies in \(Z_k\).

Any eventual period must therefore be a multiple of \(D\).
Let \(p\) be the integer period from Proposition~\ref{prop:profiles}.
For large \(n\), both \(np+D\) and \(np-D\) are zeros.
Subadditivity of \(\Gamma_k\) and periodicity give
\(\Gamma_k(x+D)\le\Gamma_k(x)\le\Gamma_k(x+D)\) on the tail.
\end{proof}

For \(v=16,\ r=14,\ k=10\) the least eventual period is one,
yet \(\Gamma_k(1)>0\).  A design of index one would have eight
blocks of size six and three blocks through each point.  Its
point-by-block incidence matrix \(N\) would satisfy
\(NN^\top=2\mathrm{Id}+\mathbf1\mathbf1^\top\), of rank 16.
Hence periodicity need not start at zero.

All integer indices at least two occur.  These small designs are
classical (see, for example, Brown~\cite{Brown} for index three).
We describe them to make the example self-contained.  For index two use the
neighborhoods in the \(4\times4\) rook graph.  The neighbors of
a cell are the six other cells in its row or column, and every
pair has two common neighbors.  For index three
take four points and twelve more labeled \(A_h,B_{jh}\)
with \(j,h\in\Z/3\Z\).  Color the pairs of the four points by
three perfect matchings.  For each pair of color \(j\) and each
\(h\), adjoin
\(A_h,B_{j+1,h},B_{j+2,h+1},B_{j+2,h-1}\) to that pair.
Also take, for each \(h\), the block of all \(A\)'s and the three
\(B_{jh}\), and the block of the six \(B_{ji}\) with \(i\ne h\).
Every pair occurs three times.  In particular, for distinct
\(B\)-groups the first eighteen blocks use each nonzero difference
of second indices twice per pair and the last six supply the
remaining occurrences.  Concatenate these two designs.

For \(v=n^2+n+1,\ r=v-2,\ k=v-n-1\), \(n\ge2\), equality
with \(\sigma_k\) in \eqref{eq:testdesign} at \(\lambda=1\)
is equivalent to the existence of a projective plane of order
\(n\).  Indeed the design has \(v\) lines, with \(n+1\) through
each point.  Each line meets all \((n+1)n\) others once.

\section{Fixed offsets and the exterior of a box}\label{sec:offsets}

The first correction describes the deficit relative to the relaxed
bound.  At fixed integer offsets from a power, the same localization
argument yields an exact polynomial for the count.

\begin{lemma}\label{lem:core}
Assume \eqref{eq:balance}.  For some \(\eta>0\) depending only on
\(\mathcal H\) and all sufficiently large \(b\), every optimal
down-set has the following properties.
\begin{enumerate}
 \item At \(Q=b^r+s\), \(1\le s\le\eta b^{r-1}\), it contains
       the whole cube \([b]^V\).
 \item At \(Q=b^r-s\), \(1\le s\le\eta b\), it is contained in
       \([b]^V\), with exactly \(s\) missing patterns on each edge.
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(h_e\) and \(T_e\) count the missing patterns inside
\([b]^e\) and the extra patterns outside, respectively.
Both are \(O(s)\) by \eqref{eq:localization}.  Put \(T=\max_e T_e\).
In the proof of \eqref{eq:escape}, the projected size at height
\(b+j\) on an incident edge is at most \(T/j\).  Thus the number
\(E_0\) of exterior tuples satisfies
\begin{equation}\label{eq:core-tail}
    E_0\le C T b^{v-r}(T/b^{r-1})^\xi .
\end{equation}

Above the power, fill the cube.  On each edge with \(T_e>s\)
discard the \(T_e-s\) least frequent extra patterns.  This costs at
most \(E_0(T_e-s)/T_e\le E_0 h_e/s\) exterior tuples on that
edge, since \(T_e\le s+h_e\).  The gain in the cube is at least
\(b^{v-r}\max h_e\), strictly larger than the total cost for
small \(\eta\) unless every \(h_e=0\).  An optimum contains all
tuples permitted by its projections.

Below the power, \(h_e\ge s+T_e\).  Discard the exterior tuples.
Keep only \(s\) missing patterns on each edge inside the cube.
On an edge attaining \(T\), each of the at least \(T\) restored
patterns adds at least
\(b^{v-r}-(m-1)s b^{v-r-1}\) tuples, since distinct edges have
union of size at least \(r+1\).  This beats \eqref{eq:core-tail}
for small \(\eta\) if \(T>0\).  With \(T=0\) the same argument
precludes any \(h_e>s\).
\end{proof}

\begin{corollary}\label{cor:poly}
Under \eqref{eq:balance}, for every fixed integer \(c\) there is
a monic \(F_c\in\Z[X]\) of degree \(v\) with
\(M_{\mathcal H}(b^r+c)=F_c(b)\) for all sufficiently large \(b\).
In particular,
\begin{equation}\label{eq:ind}
     M_{\mathcal H}(b^r-1)=(b-1)^v I_{\mathcal H}\big(1/(b-1)\big),
 \qquad I_{\mathcal H}(z)=\sum_{S\ {\rm independent}} z^{\abs S}.
\end{equation}
Here independence means containing no edge of \(\mathcal H\).
For graphs \(I_{\mathcal H}\) is the independence polynomial
\cite{GH}.
\end{corollary}
\begin{proof}
Put \(s=\abs c\).  Below the power the \(s\) omissions on an edge
form an up-set inside the last \(s\) positions in each coordinate.
Above the power there are at most \(s\) extra patterns on each edge.
Any such pattern has one coordinate in \(\{b+1,\ldots,b+s\}\)
and all others at most \(s\), by downward closure and \(b>s\).
Thus in either case there are finitely many choices of edge patterns
independent of \(b\), after translation.  Below the power mark the
last \(s\) symbols individually.  Above it mark the first \(s\)
symbols and the extra \(s\) symbols individually.  In both cases
the remaining \(b-s\) symbols have a common label.  A valid labeling
with \(j\) common labels contributes \((b-s)^j\) tuples.
For each pattern system count all tuples allowed on all edges,
so the maximum of the finite list gives the exact answer.  Two
distinct polynomials have an eventual order.  The leading term
follows from \eqref{eq:localization}.
For \(c=-1\) the only missing pattern consists entirely of the
symbol \(b\).  Its positions must form an independent set,
giving \eqref{eq:ind}.
\end{proof}

\subsection{A projection inequality outside a box}
The error in Theorem~\ref{thm:main} can hide the entire gain over
the cube just above a power.  We give a separate sharp inequality
for this gain.  It applies to unequal budgets and arbitrary boxes.

\begin{theorem}\label{thm:outside}
Let \(B=\prod_{i\in V}B_i\) be a nonempty box and let \(\A\) be
any finite family on the same coordinates.  Write
\(T_e=\abs{\pi_e\A\setminus\pi_e B}\).  If \(v\ge2\) and
nonnegative edge weights \(u_e\) cover every pair of vertices
with total weight at least one, then
\begin{equation}\label{eq:outside}
        \abs{\A\setminus B}\le\max_i\prod_{e\ni i}T_e^{u_e}.
\end{equation}
Factors of weight zero are omitted.  The edges may have different
sizes.
\end{theorem}
\begin{proof}
Let \(X\) be uniform on \(\A\setminus B\), assumed nonempty.
Fix an order and let \(I\) be the first \(i\) with \(X_i\notin B_i\).
Write \(p_i=\Pr(I=i)\), \(p_e=\sum_{i\in e}p_i\).
On the event \(I\in e\), the projection \(X_e\) determines \(I\).
Writing \(H\) for entropy with natural logarithms gives
\begin{align}
 p_e\log T_e
 &\ge p_e H(X_e\mid I\in e) \notag\\
 &=\sum_{i\in e}p_i\big(\log(p_e/p_i)+H(X_e\mid I=i)\big),
                                               \label{eq:splitentropy}
\end{align}
omitting zero masses.  For each \(i\), the edges through \(i\)
with weights \(u_e\) cover every coordinate, so their conditional
entropies sum with these weights to at least \(H(X\mid I=i)\).
They also pay for the entropy of the choice of \(i\).  Indeed, for
\(0<p_i<1\), concavity of the logarithm gives
\[
 \sum_{e\ni i}u_e\log(p_e/p_i)
 \ge \log(1/p_i)\sum_{e\ni i}u_e\frac{p_e-p_i}{1-p_i}
 \ge \log(1/p_i).
\]
The last step counts the weight on each pair \(i,j\).
For \(p_i=1\) both sides vanish.  Summing \eqref{eq:splitentropy}
with weights \(u_e\) now gives
\[
   \sum_i p_i\log\prod_{e\ni i}T_e^{u_e}
              \ge H(I)+H(X\mid I)=\log\abs{\A\setminus B},
\]
as desired.
\end{proof}

For instance, writing \(T_j\) for the exterior count after
dropping coordinate \(j\) in dimension \(d\ge3\), we get
\[
          \abs{\A\setminus B}^{d-2}\le\max_i\prod_{j\ne i}T_j .
\]
In this inequality moving one coordinate entirely outside \(B\)
and keeping the others in a box inside their original sides
gives equality.

\begin{corollary}\label{cor:gain}
Suppose \(v>r\) and \(\mathcal H\) admits nonnegative weights
covering each pair with total weight exactly one.  Write
\(\rho=(v-1)/(r-1)\).  For some \(\eta>0\), all large \(b\),
and \(1\le s\le\eta b^{r-1}\),
\begin{equation}\label{eq:gain}
 \floor{s^{1/(r-1)}}^{v-1}
      \le M_{\mathcal H}(b^r+s)-b^v\le s^\rho .
\end{equation}
For the complete \(r\)-uniform hypergraph the upper bound is attained
if and only if \(s\) is an \((r-1)\)-st power.
\end{corollary}

\begin{proof}
Keep just the positive-weight edges for the upper bound.  Their
incidence matrix satisfies
\(P^\top\operatorname{diag}(u)P=(\rho-1)\mathrm{Id}+\mathbf1\mathbf1^\top\),
by summing the pair weights at each vertex.  Thus \eqref{eq:balance}
holds with weights \(u_e/\rho\).  Apply Lemma~\ref{lem:core}
and Theorem~\ref{thm:outside} to an optimal down-set for these
edges.  For the lower bound adjoin to \([b]^V\) the box with
one coordinate fixed at \(b+1\) and all others in
\([\floor{s^{1/(r-1)}}]\).

For necessity in the complete case, use equal positive weights
and suppose equality holds.  At most two \(p_i\) are positive.
Otherwise an edge containing two positive indices and missing
a third gives strict concavity above.  Given \(I=i\) of positive
probability, \(X_i\) is constant, since its covering weight is
\(\rho>1\) and one can put it first in the entropy chain rule.
The other coordinates are independent.  Indeed, for any preceding
set of coordinates and any member of it, there is an edge containing
\(i\) and the current coordinate but omitting that member.
Equality in the chain rule bound allows its removal from the
conditioning set without changing entropy.  Iterate this argument.
Thus the conditional support is a box.

For \(e\ni i\) the projection of this box has size \(sp_i/p_e\),
by equality in \eqref{eq:splitentropy} and \(T_e=s\).
If only \(i\) is active, all \(r-1\) side products off \(i\)
are \(s\), forcing all those sides equal.  If \(i,j\) are active
and \(r\ge3\), the products for edges containing both force all
sides outside \(i,j\) equal, by exchanging one vertex at a time.
An edge containing \(i\) and missing \(j\) gives \(s\) as the
\((r-1)\)-st power of that common length.  The case \(r=2\) is
immediate.
\end{proof}

In particular \(M_{K_4^{(3)}}(b^3+a^2)=b^4+a^3\) throughout
this range.  More generally, under the hypotheses of
Corollary~\ref{cor:gain} and \eqref{eq:balance},
\(C_1^\pm(-u)=-u^\rho\) for small \(u>0\).  To see this take
\(s=\floor{u b^{r-1}}\) in \eqref{eq:gain} and compare with
\eqref{eq:coarse}.

\subsection{An exact reduction for coordinate hyperplanes}
Consider the \(d\) coordinate hyperplanes, with \(d\ge4\), and
\(Q=b^{d-1}+s\), \(1\le s\le b\).
For nonnegative integer bounds \(a_j\), denote by
\(T((a_j)_{j\in U})\) the maximum cardinality of a finite family
on coordinates \(U\) whose projection dropping \(j\) has size
at most \(a_j\).  In the use below \(\abs U=d-1\).
Lemma~\ref{lem:core} gives for all sufficiently large \(b\)
\begin{equation}\label{eq:recursion}
 M_{K_d^{(d-1)}}(Q)-b^d
    =\max_{\substack{a_{ij}\in\Z_{\ge0}\\
                     \sum_{i\ne j}a_{ij}\le s\ \forall j}}
                         \sum_i T((a_{ij})_{j\ne i}).
\end{equation}
Indeed no tuple has two exterior symbols.  A projection retaining
both would require at least \(2b+1\) extra patterns by compression.
Partition the exterior by its exceptional coordinate \(i\) and let
\(a_{ij}\) be the number of extra patterns from this class in the
projection dropping \(j\).  In class \(i\) encode the pair
\((x_i,x_l)\) as a single symbol at \(l\) for every \(l\ne i\).
There are at most \(s\) such pairs, by any projection retaining both.
This removes coordinate \(i\) while preserving the size and all
the indicated projection counts.  Conversely each family on the
right uses at most \(s\) symbols per coordinate, so it fits inside
\([b]\) on those coordinates.  Adjoin the symbol \(b+1\) at \(i\)
and take the union with the cube.

\section{Four coordinates above a cube}\label{sec:gainfour}
In the four-column problem even the gain above \(b^3\) has its
own rounding law.  Its transitions are separated by order \(\sqrt s\) in the extra budget \(s\).  In particular a single exterior
direction need not be optimal.  Two always suffice in the following
range.

\begin{theorem}\label{thm:tetraplus}
There exists \(\eta>0\) such that for every sufficiently large \(b\)
and \(1\le s\le\eta b^2\),
\[
        M_{K_4^{(3)}}(b^3+s)=b^4+F(s).
\]
Writing \(s=a^2+r\), \(a=\floor{\sqrt s}\), the gain is
\begin{equation}\label{eq:gain4}
 F(s)=\begin{cases}
 a^3+2r^2,&2r\le a,\\
 a\min\{s,a(a+1)\}+\floor{(2r-a)^2/4},&a\le2r\le3a+1,\\
 a(a+1)^2+(2r-3a-1)(r-a),&2r\ge3a+1 .
 \end{cases}
\end{equation}
\end{theorem}

Let \(M_{K_3}(s)\) be the maximum with three pair projections
of size at most \(s\).  This is exactly the best gain available
by adding tuples in only one exterior direction.  Indeed one can
encode the exterior coordinate into each other coordinate, and the
extremizers of Theorem~\ref{thm:clique} fit on \(a+1\le b\) symbols
in each coordinate.  Subtracting \eqref{eq:clique} gives
\begin{equation}\label{eq:bonus}
 F(s)-M_{K_3}(s)
     =\min\{r^2,\floor{a^2/4},(2a-r)(2a+1-r)\}.
\end{equation}
For example, at \(s=6\) the gain rises from 12 to 13.
Put \(y=\dist(\sqrt s,\Z)\).  Expanding \eqref{eq:gain4} gives
\begin{equation}\label{eq:smallwave}
 \frac{s^{3/2}-F(s)}s
     =3y-4y^2-\min(4y^2,1/4)+O(s^{-1/2}).
\end{equation}
For one exterior direction the minimum term is absent.
Both curves appear in Figure~\ref{fig:both}.

We first give an integer optimization for two directions and then
show how to account for all four.  Only the small cases of
Lemma~\ref{lem:prices} below require a finite arithmetic check.

\subsection{The cost of slices}
Set \(f(l)=\floor{l^2/4}\) and, for nonnegative integers \(s,L\),
put
\[
 H_s(L)=\max\left\{\sum_h\min(s,f(l_h)):
             l_h\in\Z_{\ge1},\quad\sum_h l_h\le L\right\}.
\]
An empty sum is allowed.  A slice using \(p,q\) symbols on two
axes has at most \(f(p+q)\) points.  If it also projects into a
fixed set of \(s\) pairs, this explains the cap.

\begin{lemma}\label{lem:perimeter}
For every \(s\ge1\), \(H_s(2s)=F(s)\).  When \(s\) is not a square
and \(0\le m,z\le a\),
\begin{equation}\label{eq:absorb}
               H_{s-m}(2s-z)+mz\le H_s(2s).
\end{equation}
\end{lemma}

\begin{proof}
At cap \(B>0\) put \(k=\lceil2\sqrt B\rceil\).
An optimum can spend exactly \(L\) using lengths \(k,k-1\) and
at most one shorter positive length.  Indeed truncate at \(k\)
and use convexity of the sequence \(f\) up to \(k-1\) to
concentrate all remaining lengths.  With \(i\) lengths \(k\) its
value is
\begin{equation}\label{eq:prices}
       iB+j f(k-1)+f(h),\qquad
       L-ik=j(k-1)+h,\quad 0\le h<k-1 .
\end{equation}
A square \(s=a^2\) gives \(H_s(2s)=a^3\) by taking \(a\)
lengths \(2a\), since \(\min(s,f(l))\le l\sqrt s/2\).

Suppose \(0<r\le a\).  For \(B=s,L=2s\) we have \(k=2a+1\)
and \(0\le i\le a\).  Up to \(i=2r\) the value is
\(a^3+ir+f(2r-i)=a^3+r^2+f(i)\), increasing weakly.
Beyond \(2r\) its difference from the value there is
\((i-2r)(r-a)+f(i-2r)\le0\).
For \(a<r\le2a\) we have \(k=2a+2\) and \(0\le i\le a\).
Put \(d=2r-3a-1\).  For \(i\le d\) the value is
\((a+1)a(a+1)+i(r-a)+f(d-i)\), increasing weakly.
For \(i\ge d\) it is
\(a^2(a+1)+i(r-a)+f(2r-a-i)\), decreasing weakly since
\(i\le a\).  This gives \eqref{eq:gain4}.  The expressions
at a remainder \(k-1\) use one extra length \(k-1\).

For \eqref{eq:absorb}, take the concentrated list at cap \(s-m\).
Here \(k\ge2a\).  If at least \(z\) lengths are at least \(k-1\),
add one to \(z\) of them and raise the cap to \(s\).  Each gains
at least \(m\), since \(f(l+1)-f(l)\ge a\) for \(l\ge2a-1\).
Otherwise the list has at most \(z\) terms.  Decreasing its cap
to \(s-a\) costs at most \((a-m)z\).  At that cap each unit of
length is worth at most \(a\), since \(s-a\le a(a+1)\).  Thus it
suffices to show
\[
                 H_{s-a}(2s-a)+a^2\le H_s(2s).
\]
If \(2r\ge a\) then \(2s-a\ge ak\) for \(k=\lceil2\sqrt{s-a}\rceil\),
which is \(2a\) or \(2a+1\).  There are at least \(a\) long
terms, so the first argument applies.  For \(2r<a\) use
\(k=2a,\ 2s-a=a(2a-1)+2r\) in \eqref{eq:prices}.
Up to \(i=2r\) the value is \(a^2(a-1)+r^2+f(i)\).
Beyond it, with \(j'=i-2r\), the change from the value at \(2r\)
is at most \(j'(r-a+1/2)+(j')^2/4+1/4\le0\), since
\(1\le j'\le a-1-2r\).  This proves the lemma.
\end{proof}

\subsection{Two directions attain the bound}
Start with the \(b\)-cube.  Use the optimizing list of lengths
for \(H_s(2s)\) just constructed.  Its sum is \(2s\), and
it has at most \(a+1\) terms, each at most \(2a+2\).
Split each length into two parts as equally as possible.
Put the smaller part first on half the odd lengths and second on
the other half.  The two column sums are \(s,s\).

Group the lengths according to this choice of order, placing even
lengths in either group.  For group \(i=1,2\), set coordinate \(i\)
to \(b+1\), and use a distinct symbol of \([b]\) at the other
coordinate of \(\{1,2\}\) for each length.  On coordinates \(3,4\)
take the initial rectangle of the two prescribed sides, truncated
to \(s\) points if necessary.  Within each group the rectangles
are nested, and their truncations can be chosen nested too.
All symbols fit since \(a+1\le b\) for small \(\eta\).
Dropping 1 or 2 thus gives at most \(s\) new patterns, and dropping
3 or 4 uses at most the corresponding column sum.

\subsection{Four directions}
By Lemma~\ref{lem:core} an optimal down-set contains the cube.
Group its exterior tuples by the first exterior coordinate \(i\)
as in Theorem~\ref{thm:outside}.  In the projection dropping
\(j\ne i\), the images of the groups with \(i\ne j\) are disjoint.
Let \(a_{ij}\) bound the size of this image, padding budgets so
\(\sum_{i\ne j}a_{ij}=s\).  Encode \(x_i\) into every other
coordinate by using the pairs \((x_i,x_l)\) as symbols there.
Group \(i\) becomes a set of \(M_i\) triples, with pair budgets
\(a_{ij}\) indexed by the dropped coordinate.  In particular,
\begin{equation}\label{eq:threevol}
  M_i\le\sqrt{\prod_{j\ne i} a_{ij}},\qquad
  M_i\le a_{ij}a_{ik}\quad(j,k\ne i,\ j\ne k).
\end{equation}

Relabel so \(M_1\) is largest and \(a_{12}\ge a_{13},a_{14}\).
Use the notation
\[
 \begin{aligned}
 u&=s-a_{12},& v&=s-a_{21},&
        w&=(s-a_{13})+(s-a_{14}),\\
 m&=\min(u,v),& z&=a_{34}+a_{43},&
        w-z&=a_{23}+a_{24}.
 \end{aligned}
\]
In particular \(2u\le w\).  Put \(M=\sum M_i\), \(t=\sqrt s\).
Slice group 1 at coordinate 2 and group 2 at coordinate 1.
The combined list of slice lengths (sums of the two side counts)
has total at most \(2s-z\), with each area at most \(s-m\).
Also \(M_3+M_4\le mz\) by \eqref{eq:threevol}, since
\(a_{32}+a_{42}=u\) and \(a_{31}+a_{41}=v\).
Thus
\begin{equation}\label{eq:twoest}
            M\le H_{s-m}(2s-z)+mz .
\end{equation}

If \(w\le2t\), group 1 alone uses length at most \(2s-w\).
The other three groups together have size at most \(f(w)\).
Indeed, writing \(d_j=s-a_{1j}\) for \(j=2,3,4\), we have
\(d_2=u\le d_3,d_4\), and
\begin{equation}\label{eq:trianglecost}
    X=a_{23}a_{24}+a_{32}a_{34}+a_{42}a_{43}
                   \le d_3 d_4\le f(w).
\end{equation}
The expression is affine in the split of each \(d_j\).  At a
corner each column goes to one row, so at most one product is
nonzero.  By \eqref{eq:threevol} the three sizes sum to at most
\(X\).  Append a length \(w\), using \(f(w)\le s\), to see that
\(M\le H_s(2s)\).

It remains to rule out \(M>F(s)\) for \(w>2t\).
Squares are settled by Corollary~\ref{cor:gain}.  For nonsquares
\eqref{eq:twoest} and Lemma~\ref{lem:perimeter} reduce the proof
of Theorem~\ref{thm:tetraplus} to the following assertion.

\begin{lemma}\label{lem:prices}
If \(s\) is not a square, \(w>2t\), and \(M>F(s)\), then
\(m,z\le a\).
\end{lemma}

\begin{proof}
We sharpen \eqref{eq:trianglecost} to
\begin{equation}\label{eq:xsharp}
       X\le u(w-u)+(\ell-u)_+^2,\qquad \ell=(w-z)/2 .
\end{equation}
Write \(p=a_{23}, q=a_{24}, x=a_{34}, y=a_{43}\), interchanging
3 and 4 if necessary so \(x\ge y\).  Then \(X\le pq+ux\).
Subtracting \(u(w-u)\) gives \((p-u)(q-u)-uy\).
If \(p,q\ge u\), use their mean \(\ell\).  If both are below
\(u\), use \(u-p\le y\), since \(p+y=d_3\ge u\).
With one on either side the difference is nonpositive.

From \eqref{eq:threevol} and Cauchy--Schwarz we obtain
\begin{equation}\label{eq:minor}
\begin{aligned}
 M_1&\le (s-w/2)\sqrt{s-u},&
 M_2+M_3+M_4&\le\sqrt{sX},\\
 M_2&\le (w-z)\sqrt{s-v}/2,& M_3+M_4&\le\sqrt{uvz}.
\end{aligned}
\end{equation}
In the first line use \(a_{21}+a_{31}+a_{41}=s\).
For the second use \(a_{31}+a_{41}=v\) and
\(a_{32}a_{34}+a_{42}a_{43}\le uz\).

\smallskip
\noindent\emph{The range \(t\ge9\).}
We have \(F(s)+1>t^3-t^2/3\).
For a direct check substitute
\(t^3\le a^3+3ar/2+3r^2/(8a)\) in the difference and
replace \(\floor{(2r-a)^2/4}\) by its lower bound
\(((2r-a)^2-1)/4\).  On splitting the middle range at \(r=a\),
the resulting four quadratics in \(r\) have positive leading
coefficients and negative discriminants for \(a\ge9\).
Put
\[
 U=u/t,\quad V=v/t,\quad W=w/t,\quad Z=z/t,\qquad
 P=1-W/(2t),\qquad G=(t^3-M)/t^2<1/3 .
\]
Since \(M_1\ge M/4\), we have \(P> (1-1/(3t))/4\ge 13/54\).
Also \(W>2\).  Hence \(PW=2tP(1-P)\ge16/9\), by checking
the endpoints \(13/54,\ 1-1/t\).  When \(P<2/3\) the same
argument gives \(tP(1-P)>3/2\).

Using \(\sqrt{s-u}\le t-u/(2t)\) in \eqref{eq:minor} gives
\begin{equation}\label{eq:pricegap}
  G\ge PU/2+W/2-
       \sqrt{U(W-U)+((W-Z)/2-U)_+^2}\ \ge PU/2 .
\end{equation}
We first show \(Z<1\).  If the positive part vanishes, the right
side before the second inequality is at least
\[
 P\left((U+W)/2-\sqrt{U(W-U)}\right)
                      \ge PW(3-\sqrt5)/4>1/3.
\]
The minimum follows by varying \(U/W\) in \([0,1/2]\).
Otherwise, if \(Z\ge1\), the radicand equals
\((W-Z)^2/4+UZ\), decreasing in \(Z\) up to \(W-2U\).
Thus
\[
             G\ge PU/2+W/2-\sqrt{(W-1)^2/4+U}.
\]
For \(2\le W\le3\), factor out \(P\) as above and minimize
over \(U\ge0\) to obtain \(G\ge P(W-1)(5-W)/8\).
This product is log-concave in \(W\), and at both endpoints
it is at least \(1/3\).  For \(W\ge3\), the same argument gives
\(G\ge P/2\), enough when \(P\ge2/3\).  Otherwise
\(P(W-1)=2tP(1-P)-P>2\), so the last displayed bound is minimized
at \(U=0\), giving \(G\ge1/2\).  This proves \(Z<1\).

Suppose now \(U,V\ge1\).  By \eqref{eq:pricegap}, \(P<2/3\).
Write \(K=tP(1-P)>3/2\) and \(D=PU+(1-P)V\ge1\).
Apply the second line of \eqref{eq:minor} and
\(\sqrt{s-v}\le t-v/(2t)\) to get
\[
 \begin{aligned}
 G&\ge D/2+(1-V/(2t))Z/2-\sqrt{UVZ/t}\\
  &\ge (1-\sqrt{Z/K})D/2+Z/4
   \ge 1/2-1/(4K)>1/3 .
 \end{aligned}
\]
Here \(D\ge2\sqrt{P(1-P)UV}\), \(V\le t\), and the penultimate
inequality completes a square.  This contradiction proves
\(m<t\), as required.

\smallskip
\noindent\emph{The range \(t<9\).}
For clarity we give the complete finite check of
\eqref{eq:xsharp}--\eqref{eq:minor} in this range.  Use integer
square roots \(J(n)=\floor{\sqrt n}\).  In the following pseudocode
all interval endpoints are included.  The first test eliminates
\(z>a\), using monotonicity of \eqref{eq:xsharp} in \(z\).
The second eliminates \(m>a\).  If \(u=0\) or \(z=0\), \eqref{eq:twoest} already suffices.
\par\smallskip\noindent\begin{minipage}{\linewidth}
\begin{verbatim}
for s = 2,...,80 with s nonsquare:
    a = J(s),  H = F(s)
    for w = J(4s)+1,...,2s and u = 1,...,floor(w/2):
        R = floor(J((2s-w)^2 (s-u))/2)
        if 4R <= H: continue
        B(j) = floor(J(s (4u(w-u) + max(w-j-2u,0)^2))/2)
        check R + B(a+1) <= H
        if u <= a or R + B(0) <= H: continue
        for z = 1,...,a and v = a+1,...,s:
            check R + floor(J((w-z)^2 (s-v))/2) + J(uvz) <= H
\end{verbatim}
\end{minipage}
\par\smallskip
The two checks give respectively \(75\,641\) and \(1\,293\,396\)
comparisons, with no violations.  The numbers of inner comparisons
for \(a=1,\ldots,8\) are \(0,0,213,4028,23960,96816,322651,845728\).
\end{proof}

\section{A sharp union theorem for coordinate lines}\label{sec:lines}

For the hypergraph of coordinate hyperplanes, forbidden cylinders
are unions of lines.  We determine the extremum for unequal quotas.
Write \(L_b(s_1,\ldots,s_d)\) for the minimum size of a union in
\([b]^d\) of \(s_i\) distinct lines parallel to direction \(i\),
for \(1\le i\le d\).  Throughout this section \(d\ge2\).
A matching is a collection of disjoint unordered pairs of indices.

\begin{theorem}\label{thm:lines}
For \(1\le s_i\le b\), with \(t_i=s_i-1\),
\begin{equation}\label{eq:lines}
 L_b(s_1,\ldots,s_d)
     =1+(b-1)\sum_i s_i-\max_{M\ {\rm matching}}
                              \sum_{\{i,j\}\in M}t_i t_j .
\end{equation}
The right side is a lower bound also when some \(s_i>b\).
\end{theorem}

\begin{proof}
Use symbols \(0,\ldots,b-1\).  On a line in direction \(i\),
the other \(d-1\) coordinates form its base.  We may assume that
the chosen bases in each direction form a down-set.  Indeed,
compress the complement of the union as in
Section~\ref{subsec:compression}.  Its projections cannot increase, so
there remain at least \(s_i\) missing bases in each direction.
After reversing the order in each coordinate, choose a down-set
of exactly \(s_i\) of these bases.  The new union is no larger.

Call the point with \(i\)-th coordinate zero the anchor of the
line.  The remaining \(b-1\) incidences are called positive.
We count the savings from \(b\sum_i s_i\), that is, the number
of incidences beyond the first at each covered point.
All \(d\) origin lines occur.  Charging the anchors separately
accounts for at most \(\sum_i s_i-1\) savings, as the origin
must be counted once.

Write \(p_{ij}\) for the number of bases in direction \(i\)
supported just on coordinate \(j\), and \(m_i\) for the number
supported on at least two coordinates.  Thus
\(\sum_{j\ne i}p_{ij}+m_i=t_i\).
At a point with two nonzero coordinates \(i,j\), savings among
positive incidences occur precisely when both corresponding lines
are present.  Summed over this support they give \(p_{ij}p_{ji}\).
At points with at least three nonzero coordinates, bound the
savings by the number of intersecting pairs of positive incidences.
Such a pair in directions \(i,j\) uses two bases counted by
\(m_i,m_j\).  Each of the \(m_i\) lines meets at most \(p_{ji}\)
of the other lines at such points, by downward closure in the
base of direction \(j\).  The contribution is at most
\[
              \min\{m_i p_{ji},m_j p_{ij},m_i m_j\}.
\]

Put \(x_{ij}=p_{ij}/t_i,\ y_i=m_i/t_i\), setting all these
entries to zero when \(t_i=0\).  Define
\begin{equation}\label{eq:lineweights}
 z_{ij}=x_{ij}x_{ji}+
              \min\{y_i x_{ji},y_j x_{ij},y_i y_j\}.
\end{equation}
We have proved the more precise lower bound
\begin{equation}\label{eq:beforeEd}
             1+(b-1)\sum_i s_i-\sum_{i<j} t_i t_j z_{ij}
\end{equation}
for the union.  We claim that \(z\) lies in the matching polytope.
The degree inequalities follow from
\(z_{ij}\le x_{ij}(x_{ji}+y_j)\le x_{ij}\).
For any set of indices \(U\), independently let each \(i\in U\)
point to \(j\in U\) with probability \(x_{ij}\) and abstain with
the remaining probability, which is at least \(y_i\).
Count one for each reciprocal pair and one half for each arrow
to an abstaining vertex.  The expected score is at least
\(\sum_{\{i,j\}\subseteq U} z_{ij}\), by bounding the minimum
in \eqref{eq:lineweights} by the mean of its first two entries.
If no vertex abstains, only reciprocal pairs count.  Otherwise
the score is at most half the number of nonabstaining vertices.
In either case the score is at most \(\floor{\abs U/2}\).
Edmonds' matching polytope theorem \cite{Edmonds} proves the claim
and the lower bound in \eqref{eq:lines}.

For equality, choose a maximizing matching, pairing all but at
most one index.  For each matched pair \(i,j\), use the origin
lines and the \(t_i\) bases along axis \(j\) in direction \(i\),
and conversely for \(j\).  An unmatched index can put its nonzero
bases along any other axis.  All nonorigin anchors are covered by
positive incidences on origin lines.  The matched pairs save exactly
the additional \(t_it_j\) incidences, proving equality.
\end{proof}

\subsection{Removing the alphabet restriction}
Put \(k=\floor{d/2}\) and
\[
          L_0=1+d(b-1)s-k(s-1)^2 .
\]
The preceding theorem gives \(b^d-L_0\) as the optimum in the
\(b\)-cube when every hyperplane projection has size at most
\(b^{d-1}-s\).  We next prove that a larger alphabet cannot improve
this value for \(d\ge4\) and large \(b\), uniformly for \(1\le s\le b\).
The difficulty is at \(s\) close to \(b\), where an extra forbidden
line can cost very little if it completes a coordinate plane.

We record a stability consequence of \eqref{eq:lineweights}.
For the full set of indices, let
\[
 Z=\sum_{i<j}z_{ij},\qquad R=\sum_{i<j}x_{ij}x_{ji},\qquad
                 \epsilon_i=1-\max_{j\ne i}x_{ij}.
\]
In the random experiment just used let \(P_0\) be the probability
of fewer than \(k\) reciprocal pairs.
For a constant \(C_d\) depending only on \(d\),
\begin{equation}\label{eq:lineclose}
 \epsilon_i\epsilon_j\le P_0\le k-R\le C_d(k-Z)
                                             \qquad(i\ne j).
\end{equation}
Indeed, two abstentions cost at least \(1/2\) in the score, so
\(y_i y_j\le2(k-Z)\) for each pair.  By \eqref{eq:lineweights}
this gives the last inequality.  The middle one is immediate.
For the first, condition on the choices outside \(i,j\).
If \(k-1\) reciprocal pairs are already present, there is at most
one other available vertex.  If it points to \(i\), it suffices
for \(i\) to avoid that vertex and \(j\) to avoid \(i\) to prevent
a full matching.  The other cases follow by interchanging the
vertices or just preventing \(i,j\) from pointing to one another.
If \(k-2\) pairs are present, at most three other vertices are
available.  To complete the matching, \(i,j\) must both pair
with these vertices.  At least one has at most one possible
partner to avoid.  Fewer existing pairs cannot be completed.
This proves \eqref{eq:lineclose}.

\begin{theorem}\label{thm:free-lines}
For fixed \(d\ge4\), all sufficiently large \(b\), and \(1\le s\le b\),
\begin{equation}\label{eq:free-lines}
    M_{K_d^{(d-1)}}(b^{d-1}-s)=b^d-1-d(b-1)s+k(s-1)^2 .
\end{equation}
\end{theorem}

\begin{proof}
Suppose to the contrary there is a sequence with \(b\to\infty\)
where an optimal down-set has more than \(b^d-L_0\) tuples.
Here \(b\) is the nearest integer to \((b^{d-1}-s)^{1/(d-1)}\)
for large \(b\).  In the projection dropping \(i\), let \(T_i\)
be the number of patterns outside the cube.  Relabel so that
\(T_1\ge\cdots\ge T_d\).  By \eqref{eq:localization}, \(T_1=O_d(s)\).
In the cube at least \(s+T_i\) lines in direction \(i\) must be
absent.  Select this many missing bases as down-sets in reversed
order.  Write \(\Delta\) for the size of their union minus \(L_0\)
and \(E_0\) for the number of exterior tuples of the optimal family.
Our assumption implies \(0\le\Delta<E_0\), and \(T_{d-1}\ge1\).

For tuples with coordinate \(i\) outside, the projections dropping
\(j\ne i\) have sizes at most \(T_j\).  Each coordinate is covered
at least \(d-2\) times, whence
\begin{equation}\label{eq:exterior}
 E_0\le\sum_i\left(\prod_{j\ne i}T_j\right)^{1/(d-2)}
                      \le dT_1^{1/(d-2)}T_2 .
\end{equation}
Put \(h=b-s,\ t=s-1\) locally.
Trim all quotas except the first to \(s\).  The lower bound in
\eqref{eq:lines} with only one larger quota gives
\begin{equation}\label{eq:hcost}
                             \Delta\ge hT_1.
\end{equation}

\smallskip
\noindent\emph{Large exterior projections.}
If \(T_1\to\infty\) along a subsequence, then
\eqref{eq:exterior} and \eqref{eq:hcost} give \(h=o(T_2)\),
since \(d\ge4\).  In particular \(s\sim b\).
Trim all quotas to \(s\), taking care at \(i=1,2\) to ensure
\[
    \max_j p_{ij}\le t-r_i,\qquad
    r_i=\min\{(T_i-h)_+,\floor{t/3}\}.
\]
To see that this is possible, if an axis contains at least \(s-r_i\)
bases including the origin, retain its first \(s-r_i\).
At least \(T_i-h\) bases lie off that axis, since its length is
at most \(b\).  Choose \(r_i\) of these in increasing order of
their coordinate along the axis, breaking ties by a linear extension
of the coordinate order.  The selected off-axis coordinates along
that axis are less than \(r_i\), by downward closure, so their
required on-axis predecessors have been retained.  The other axes
have at most \(r_i\) nonorigin points.  If no axis was that long,
any down-set of size \(s\) suffices.

Apply \eqref{eq:beforeEd} and \eqref{eq:lineclose} to the trimmed
quotas.  The original union is at least as large, giving
\[
      \Delta\ge t^2(k-Z)\ge r_1r_2/C_d .
\]
Since \(T_1=O_d(s)\) and \(h=o(T_2)\), the last expression is
\(\Omega_d(T_1T_2)\), contradicting \eqref{eq:exterior}.

\smallskip
\noindent\emph{Bounded exterior projections.}
We may now assume all \(T_i\) and \(h\) are fixed, passing to
a subsequence.  Use \(z,x\) from the original quotas \(s+T_i\)
and put \(d_i'=\sum_j z_{ij}\).  Expanding \eqref{eq:beforeEd} gives
\begin{equation}\label{eq:linegap}
 \Delta\ge t^2(k-Z)+t\sum_i T_i(1-d_i')
             +h\sum_i T_i-\sum_{i<j}T_iT_j z_{ij}.
\end{equation}
If every \(T_i\le h\), the last sum is at most
\((h/2)\sum_i T_i\).  Also no tuple can have two exterior
coordinates, since downward closure would give at least \(b\)
outside patterns in a projection retaining both.  In
\eqref{eq:exterior} we may therefore replace \(T_j\) in the
\(i\)-th product by the number of these patterns exterior at \(i\),
which sum to \(T_j\) over \(i\ne j\).  The arithmetic-geometric
mean inequality gives
\[
       E_0\le \frac{h^{1/(d-2)}}{d-1}\sum_i T_i
                    \le \frac h2\sum_i T_i\le\Delta .
\]
Here \(h\ge1\) since \(T_{d-1}>0\).

It remains to treat a vertex with \(T_i>h\).
Since \(\Delta<E_0=O(1)\), \eqref{eq:linegap} implies
\(k-Z=O(t^{-2})\) and \(d_i'=1-O(t^{-1})\) whenever \(T_i>0\).
By \eqref{eq:lineclose}, \(P_0=O(t^{-2})\) and \(Z-R=O(t^{-2})\).
Pass to a limit of all choice probabilities.  In the limit there
are \(k\) reciprocal pairs almost surely, and each vertex with
\(T_i>0\) belongs to one almost surely, since its reciprocal
pair probability is \(\sum_j x_{ij}x_{ji}=d_i'+O(t^{-2})\).
For any vertex \(i\) paired almost surely, each choice \(j\) with
\(x_{ij}>0\) must satisfy \(x_{ji}=1\), so \(j\) has reciprocal
pair probability \(x_{ij}\).  If \(i\) had no deterministic
partner, it would have at least two choices \(j_1,j_2\) with
\(0<x_{ij_1},x_{ij_2}<1\), forcing \(T_{j_1}=T_{j_2}=0\) and
contradicting \(T_{d-1}\ge1\).  Thus every vertex paired almost
surely has a deterministic partner.  Since \(T_{d-1}\ge1\) and
there are \(k\) reciprocal pairs almost surely, all vertices are
in fixed pairs for even \(d\), while for odd \(d\) the first
\(d-1\) pair among themselves and \(T_d=0\).

In the sequence, any nonpartner choice by a paired vertex,
including abstention, if present has probability at least
\(1/(t+T_i)\).  With probability \(1-o(1)\) all other paired
vertices follow their limiting choices.  Hence a deviation would
contradict \(P_0=O(t^{-2})\) unless \(d\) is odd, the deviation
points to vertex \(d\), and that vertex points back with probability
\(1-O(t^{-1})\).  At most one paired vertex can do so.  Since
\(T_i>h\) prevents a pure row of length \(t+T_i>b-1\), there
is exactly one such exceptional vertex \(i\).  Let \(j\) be its
limiting partner.

All paired vertices other than \(i\) now use only their partner
axis.  Vertex \(i\) uses its partner axis and axis \(d\), putting
at least \(T_i-h\) nonorigin bases on the latter.  There is no
mixed-pair contribution in \eqref{eq:lineweights}, as only vertex
\(d\) can have mixed bases.  In the product sum for the limiting
matching, the pair \(i,j\) therefore contributes at most
\[
     (t+T_i)(t+T_j)-p_{id}T_j,
\]
including any contribution from \(i,d\), since \(p_{di}\le t\).
Its resulting contribution to the excess of the union over \(L_0\)
is at least \(h(T_i+T_j)-T_iT_j+p_{id}T_j\ge hT_i\).
All other pairs have nonnegative excess as their \(T\)'s are at
most \(h\).  Finally \(T_d=0\) forces all exterior tuples to be
exterior only at \(d\).  Thus \(1\le h\) and
\[
      E_0\le\left(\prod_{l\ne d}T_l\right)^{1/(d-2)}
                  \le h T_i^{1/(d-2)}\le hT_i\le\Delta ,
\]
the final contradiction.
\end{proof}

\section{The complete graph}\label{sec:clique}
In the rest of the paper all projections are pairwise.  Set
\[
    t=\sqrt Q,\qquad a=\floor t,\qquad \theta=t-a,\qquad
    \delta=\dist(t,\Z).
\]
In this section alone let \(r=Q-a^2\).

\begin{theorem}[Complete graphs]\label{thm:clique}
For every \(v\ge2\) and every \(Q\ge1\),
\begin{equation}\label{eq:clique}
 M_{K_v}(Q)=a^v+
 \begin{cases}
  r^{\,v-1},&0\le r\le a,\\
  \displaystyle\sum_{j=0}^{v-1}a^{v-1-j}(r-a)^j,&a\le r\le 2a .
 \end{cases}
\end{equation}
\end{theorem}

Both expressions give \(a^{v-1}(a+1)\) at the transition.
In the first range an extremizer extends the cube \([a]^v\) in one
direction.  In the second range the coordinates can be ordered so
that each successive direction contributes one term of the sum.

To attain \eqref{eq:clique}, start with \([a]^v\).
For \(0<r\le a\) adjoin
\(\{a+1\}\times[r]^{v-1}\).  Each projection gains at most \(r\)
pairs.  For \(a\le r\le2a\), put \(d=r-a\) and adjoin the disjoint sets
\begin{equation}\label{eq:wings}
        [d]^{j-1}\times\{a+1\}\times[a]^{v-j},
                      \qquad 1\le j\le v .
\end{equation}
Here a zeroth power consists of the empty tuple.  For a pair of
indices \(i<j\) we gain at most \(a\) pairs with the extra symbol in
position \(i\) and at most \(d\) with it in position \(j\).
The two constructions have the required cardinalities.

For the upper bound we induct on \(v\), the case \(v=2\) being
\(M_{K_2}(Q)=Q\).  Fix a down-set \(\A\), slice it at one
coordinate \(i\), and number the remaining \(k=v-1\) coordinates
from \(1\) to \(k\).  Let \(f_j(s)\) be the number of symbols
available in coordinate \(j\) when the slicing coordinate equals
\(s\).  The sequences are nonincreasing, and
\begin{equation}\label{eq:rows}
       \sum_{s\ge1} f_j(s)\le Q\quad(1\le j\le k).
\end{equation}
We pad by zeros.  Set \(b=a+1\).  Since \(Q<b^2\), every sequence
has at most \(a\) entries at least \(b\).

\subsection{Below the transition}
Suppose \(0\le r\le a\).  Among all ordered pairs of coordinates
choose the slicing coordinate and coordinate \(1\) so that
\[
                R=\#\{s:f_1(s)\ge b\}
\]
is as large as possible.  For \(s>R\) all \(f_j(s)\le a\).
For \(s>a\) we also have \(f_j(s)\le R\), since in the transposed
two-coordinate projection \(f_j(a+1)\) is the number of rows of
length at least \(b\).

By induction the first \(R\) slices contain at most
\(R(a^{v-1}+r^{v-2})\) tuples in all.  If \(R\ge r\), bound each
remaining slice by \(a^{v-2} f_1(s)\).  This gives
\[
 \begin{aligned}
 \abs{\A}
 &\le R(a^{v-1}+r^{v-2})+a^{v-2}(Q-Rb)\\
 &=a^v+r a^{v-2}-R(a^{v-2}-r^{v-2})\le a^v+r^{v-1}.
 \end{aligned}
\]
If \(R\le r\), the remaining sum of the \(f_1(s)\) is at most
\(a(a-R)+r-R\).  For \(R<s\le a\) the multiplier of \(f_1(s)\)
is at most \(a^{v-2}\) and the sum on this range is at most \(a(a-R)\).
Beyond \(a\) the multiplier is at most \(R^{v-2}\).
Allocating as much as possible to the larger multiplier yields
\[
      \abs{\A}\le a^v+Rr^{v-2}+(r-R)R^{v-2}\le a^v+r^{v-1}.
\]

\subsection{A product estimate}
On a link of \(k\) distinct singletons, write
\begin{equation}\label{eq:H}
 H(y)=-D_J(-y)=h+\prod_{j=1}^k\min\{1,y_j-h\},
        \qquad h=\floor{\min_j y_j},\quad y\in\R^k.
\end{equation}
Thus \(H\) is nondecreasing, \(1\)-Lipschitz in the \(\ell^1\)
norm, and \(H(y+n\mathbf1)=H(y)+n\) for \(n\in\Z\).
For rows \(p(s)\in[0,1]^k\), \(1\le s\le L\), with
\(y=\sum_s p(s)\), we have
\begin{equation}\label{eq:product}
             \sum_s\prod_j p_j(s)\le H(y).
\end{equation}
Indeed the boxes with sides \(p(s)\) have total missing volume at
least \(D_J(L\mathbf1-y)=L-H(y)\) by Lemma~\ref{lem:combine}.
For any real \(y\) and \(c\in[0,1]^k\), subadditivity gives
\begin{equation}\label{eq:holes}
        H(y+c)-H(y)\le D_J(c)=1-\prod_j(1-c_j).
\end{equation}

\subsection{Above the transition}
Suppose \(a\le r\le2a\).  Write \(x=(r-a)/a\) and
\(D_h(x)=\sum_{l=0}^{h-1}x^l\), with \(D_0=0\).
The target is \(a^v+a^kD_{k+1}(x)\).  Any slicing coordinate
will do.  Order the other coordinates so that
\[
 R_j=\#\{s:f_j(s)\ge b\},\qquad u_j=R_j/a,\qquad
                         1\ge u_1\ge\cdots\ge u_k\ge0 .
\]
For \(s\le a\) put \(c_j(s)=(1-f_j(s)/a)_+\) and
\(C_j=\sum_{s=1}^a c_j(s)\), where \(z_+=\max(z,0)\).
We measure the excess of the first column above \(b\) by
\[
  E=\frac1a\sum_{s\le a}(f_1(s)-b)_+,\qquad
  g=\frac1a\sum_{R_2<s\le R_1}(f_1(s)-b)_+ .
\]
The second sum is over slices with only one column exceeding \(a\).
We have \(E\ge g\) and, crucially,
\begin{equation}\label{eq:surplus}
                 g>0\quad\Longrightarrow\quad E-g\ge u_2 .
\end{equation}
Indeed, positive excess on any such slice entails an excess of at
least one symbol on each of the first \(R_2\) slices.

Consider a slice \(s\le a\), with \(h\) columns exceeding \(a\).
If \(h\ge2\), count first on these \(h\) coordinates by induction,
then multiply by the sizes of the remaining columns.  The resulting
bound is
\[
   \big(a^h+a^{h-1}D_h(x)\big)\prod_{j>h}f_j(s)
      \le a^k\prod_{j=1}^k(1-c_j(s))+a^{k-1}D_h(x).
\]
The right side works also for \(h=0\).  For \(h=1\) we add
\(a^{k-1}(f_1(s)-b)_+\), using the full product of column sizes.
The number of slices on which \(h\ge j\) is \(R_j\).
Summing, subtracting \(a^v\), and dividing by \(a^k\), the first
\(a\) slices contribute at most
\begin{equation}\label{eq:head}
 \sum_{j=1}^k u_jx^{j-1}+g
     -\sum_{s=1}^a\left(1-\prod_{j=1}^k(1-c_j(s))\right).
\end{equation}

On slices \(s>a\) all \(f_j(s)\le a\).
By \eqref{eq:rows} the sums of the tails \(f_j(s)/a\) are bounded
coordinatewise by \(y+C\), where
\[
      y=(1+x-u_1-E,\,1+x-u_2,\ldots,1+x-u_k).
\]
To see this, the sum of \(f_j(s)/a\) on the first \(a\) slices is
at least \(a+u_j-C_j\), with the additional term \(E\) for \(j=1\).
Applying \eqref{eq:product} gives a normalized tail bound of
\(H(y+C)\).  We may have \(y_1<0\), which explains the real domain
in \eqref{eq:holes}.  Using that inequality successively with the
vectors \(c(s)\) cancels the last sum in \eqref{eq:head}.  Thus
\begin{equation}\label{eq:slice}
    \frac{\abs{\A}-a^v}{a^k}\le
                    \sum_{j=1}^k u_jx^{j-1}+g+H(y).
\end{equation}

\begin{lemma}\label{lem:onebox}
For \(x\in[0,1]\) and \(z\in[0,1]^k\),
\[
  \sum_{j=1}^k z_j x^{j-1}
      +H\big((1+x)\mathbf 1-z\big)\le D_{k+1}(x).
\]
\end{lemma}
\begin{proof}
If all \(z_j\le x\), the last term is \(1+\prod_j(x-z_j)\),
at most \(1+x-z_1\), which suffices.  Otherwise the minimum
entry of the argument of \(H\) is less than 1.  Raising all \(z_j<x\)
to \(x\) leaves \(H\) unchanged.  On \([x,1]^k\) the last term
equals \(\prod_j(1+x-z_j)\), so the objective is affine in each
variable separately.  It is maximized at a corner.  If there are
\(h\) entries equal to 1, placing them first gives the largest
value, namely
\[
                 xD_k(x)+(1-x)D_h(x)+x^h=D_{k+1}(x).\qedhere
\]
\end{proof}

If \(u_1+g\le1\), decrease \(E\) to \(g\) on the right of
\eqref{eq:slice} and apply Lemma~\ref{lem:onebox} to
\((u_1+g,u_2,\ldots,u_k)\).
If \(u_1+g>1\), then \eqref{eq:surplus} gives \(y_1<x-u_2\).
When \(u_2\le x\), all other entries of \(y\) are at least 1.
When \(u_2>x\), we have \(y_1<0\) and all other entries are
nonnegative.  In either case \eqref{eq:H} gives \(H(y)=y_1\).
The right side of \eqref{eq:slice} is therefore at most
\[
          1+x-u_2+\sum_{j=2}^k u_jx^{j-1}\le D_{k+1}(x).
\]
This completes the induction and the proof of Theorem~\ref{thm:clique}.

\section{A sharp bound for arbitrary graphs}\label{sec:reduction}
Write \(G=(V,E)\), \(v=\abs V\), \(m=\abs E\), and set
\(M_\varnothing(Q)=1\) for the empty graph.
Let \(\alpha=\alpha(G)\) be the independence number and let
\[
 \tau=\tau(G)=
 \max\left\{\sum_{i\in V}x_i:\ 0\le x_i\le1,\quad
                         x_i+x_j\le1\ \ (ij\in E)\right\}.
\]
Thus \(\tau\) is the fractional relaxation using the edge inequalities.
Write \(\gap=\tau-\alpha\) for the additive gap.
The usual fractional cover bound gives
\(M_G(Q)\le Q^\tau\).  Indeed, the dual linear program covers each
vertex by nonnegative weights on edges and singletons.  The projection
inequality for such a cover bounds \(\abs{\A}\) by the product of the
projection sizes raised to their weights
\cite{AGM,BT,CFGS}.  For an optimal \(x\), the box with side lengths
\(\floor{Q^{x_i}}\) gives \(M_G(Q)\sim Q^\tau\) for each fixed \(G\).

\begin{theorem}[Rounding the fractional bound]\label{thm:bound}
Let \(w=\max\{a,Q/(a+1)\}\).  For every finite simple graph,
\begin{equation}\label{eq:finite}
   M_G(Q)\le Q^\alpha w^{2\gap}
       = Q^\tau\left(\frac{w^2}{Q}\right)^\gap .
\end{equation}
Equality holds whenever \(Q=a^2\) or \(Q=a(a+1)\).  In particular,
\begin{equation}\label{eq:consecutive}
       M_G(a(a+1))=a^{2\tau-\alpha}(a+1)^\alpha .
\end{equation}
\end{theorem}

For a nonsquare \(Q\), one has \(w<\sqrt Q\).  Consequently the
fractional bound is attained at even one nonsquare value of \(Q\)
if and only if \(\alpha=\tau\).  In that case an independent set
gives equality at every \(Q\).

A slice can force some coordinates to use at most \(a\) symbols.
To keep track of this constraint, fix \(U\subseteq V\) and let
\(M(G,U;Q)\) be the maximum with the additional requirement that each
coordinate outside \(U\) use at most \(a\) symbols.  Thus
\(M(G,V;Q)=M_G(Q)\).  For \(S\subseteq V\) let \(N(S)\) be the set
of all vertices adjacent to at least one vertex of \(S\).  Put
\begin{equation}\label{eq:deficiency}
 \alpha_U=\alpha(G[U]),\qquad
 e_U=\max_{\substack{I\subseteq U\\ I\ {\rm independent}}}
                     (\abs I-\abs{N(I)}),\qquad
 \tau_U=\frac{\abs V+e_U}{2}.
\end{equation}
Here \(N(I)\) is taken in the whole graph, and the empty independent
set is allowed.

The number \(\tau_U\) is the optimum of the linear program defining
\(\tau\) with \(x_i\le1/2\) for \(i\notin U\).  Indeed, for
\(1/2<s\le1\) the set \(I_s=\{i:x_i\ge s\}\) is independent and
contained in \(U\).  Every neighbor of \(I_s\) has value at most
\(1-s\).  Consequently
\[
 \sum_i(x_i-1/2)=
   \int_{1/2}^1\big(\abs{I_s}-\abs{\{i:x_i\le1-s\}}\big)\,ds
    \le e_U/2 .
\]
Equality follows by taking 1 on a maximizing set \(I\), 0 on its
neighbors and \(1/2\) elsewhere.  In particular \(\tau_V=\tau\)
and \(2\tau\) is an integer.

\subsection{An exact factorization}
When \(U=V\), the maximizers in \eqref{eq:deficiency} are the
critical independent sets.  Their matching property and the
associated decomposition of the independence number are discussed
by Larson~\cite{Larson}.  We use the matching to factor the
projection maximum at each \(Q\), allowing restricted coordinates.

\begin{lemma}\label{lem:strip}
Suppose a nonempty independent set \(I\subseteq U\) attains \(e_U\).
Write \(J=N(I)\), \(l=\abs I\), and let \(G',U'\) be obtained by
deleting \(I\cup J\).  Then
\begin{equation}\label{eq:strip}
  M(G,U;Q)=Q^l M(G',U';Q),\qquad
  \alpha_{U'}=\alpha_U-l,\qquad \tau_{U'}=\tau_U-l ,
\end{equation}
where the primed parameters are computed in \(G'\).
\end{lemma}

\begin{proof}
There is a matching of \(J\) into \(I\).  Otherwise Hall's theorem
\cite{Hall} gives \(T\subseteq J\) with fewer than \(\abs T\)
neighbors in \(I\).  Removing those neighbors from \(I\) strictly
increases the difference in \eqref{eq:deficiency}.
Each matched pair takes at most \(Q\) values, as does each unmatched
vertex of \(I\).  The projection onto the remaining vertices is a
feasible family for \(G'\).  This proves the upper bound in
\eqref{eq:strip}.  For equality, let \(I\) vary freely, fix \(J\),
and take an optimal family on \(G'\).  The edges between \(J\) and
the remaining vertices see at most \(Q\) pairs.

The matching bounds the contribution of \(I\cup J\) to any
independent set by \(l\), and \(I\) can be adjoined to any
independent set in \(U'\).  Finally \(e_{U'}=0\), since a set of
positive difference there could be adjoined to \(I\), contradicting
maximality.  These facts give both parameter identities.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:bound}}
Let \(z=Q/w\) and \(L=z/w\), so
\[
             a\le w\le\sqrt Q\le z\le a+1,\qquad L\ge1 .
\]
We prove, by induction on \(\abs V\), that
\begin{equation}\label{eq:withcaps}
              M(G,U;Q)\le w^{2\tau_U} L^{\alpha_U},
\end{equation}
with equality at \(Q=a^2\) and \(Q=a(a+1)\).
If \(U\) is empty the exact count is \(a^{\abs V}\).  If a nonempty
set in Lemma~\ref{lem:strip} exists, use induction in \eqref{eq:strip}
and \(w^2L=Q\).  Thus we may assume \(U\ne\varnothing\) and
\begin{equation}\label{eq:strictU}
       \abs{N(I)}>\abs I\quad
        \text{for all nonempty independent }I\subseteq U .
\end{equation}
Then \(2\tau_U=v=\abs V\).

Choose \(i\in U\), compress the family, and use the slice counts
\(f_j(s)\) from Section~\ref{sec:clique} for all neighbors \(j\)
of \(i\).  Choose a neighbor \(j_0\) for which the number \(R\) of
rows of length at least \(a+1\) is greatest.  This number can be zero.
On each of the first \(R\) slices, delete \(i\).  Every independent
set among the remaining unrestricted vertices has lost at most one
neighbor, so its difference is at most zero by \eqref{eq:strictU}.
Its size is at most \(\alpha_U\).  The induction hypothesis gives
at most \(w^{v-1}L^{\alpha_U}\) tuples per slice.

On all later slices each neighbor of \(i\) uses at most \(a\) symbols.
Fix also the symbol at \(j_0\), delete \(i,j_0\), and declare the other
neighbors of \(i\) restricted.  An independent set among the new
unrestricted vertices had no neighbor \(i\), so it has lost at most
one neighbor, \(j_0\).  It can be enlarged by adjoining \(i\) in
the original graph, hence has size at most \(\alpha_U-1\).
There are at most \(Q-(a+1)R\) choices of the two fixed symbols
over these later slices.  Adding the two bounds gives
\[
 \begin{aligned}
 \abs\A
 &\le Rw^{v-1}L^{\alpha_U}
       +(Q-(a+1)R)w^{v-2}L^{\alpha_U-1}\\
 &= w^{v-2}L^{\alpha_U-1}\big(Q+R(z-a-1)\big)
 \le w^v L^{\alpha_U}.
 \end{aligned}
\]
At \(Q=a^2\) the full cube \([a]^v\) attains the bound.  At
\(Q=a(a+1)\) use \(a+1\) symbols at the vertices of a maximum
independent set of \(G[U]\) and \(a\) elsewhere.  This proves
\eqref{eq:withcaps}, and setting \(U=V\) gives the theorem.

\subsection{The part of a graph that contributes a loss}
Return to \(U=V\) and apply Lemma~\ref{lem:strip} until no nonempty
maximizer remains.  For brevity, a nonempty connected graph \(H\)
is called \emph{irreducible} here if it is independence irreducible
in the sense of Larson~\cite{Larson}, that is, if
\begin{equation}\label{eq:strict}
       \abs{N_H(I)}>\abs I
         \quad\text{for every nonempty independent set }I\subseteq V(H).
\end{equation}
The remaining components \(H_1,\ldots,H_s\) are irreducible.
Projecting onto components gives an upper bound by the product
of their maxima.  Taking the Cartesian product gives equality.
For an integer \(l\ge0\) we therefore have
\begin{equation}\label{eq:factor}
 \begin{aligned}
 M_G(Q)&=Q^l\prod_{\nu=1}^s M_{H_\nu}(Q),\\
 \tau(G)&=l+\tfrac12\sum_\nu\abs{V(H_\nu)},&
 \alpha(G)&=l+\sum_\nu\alpha(H_\nu).
 \end{aligned}
\end{equation}
The reduction is fixed once and for all, independently of \(Q\).
Each irreducible component has positive gap, by applying
\eqref{eq:strict} to a maximum independent set.

The following positive weighting is a normalized form of
regularizability in the sense of Berge~\cite{Berge}.  We include
the short matching argument.

\begin{lemma}\label{lem:balanced}
An irreducible graph is nonbipartite, has minimum degree at least two,
and admits rational edge weights \(\lambda_{ij}>0\) with
\(\sum_{j\sim i}\lambda_{ij}=1\) at each vertex.
\end{lemma}

\begin{proof}
Use the larger class of a putative bipartition and then singleton
sets in \eqref{eq:strict}.  To obtain the weights, we first claim
that \(\abs{N(S)}>\abs S\) for every nonempty proper vertex set
\(S\).  Put \(I=S\setminus N(S)\).  If \(I\ne\varnothing\), it is
independent, all its neighbors are outside \(S\), and \(N(S)\)
also contains \(S\setminus I\).  If \(I=\varnothing\), use
connectedness to find a neighbor outside \(S\).

Take two copies of the vertex set and join the left copy of \(i\)
to the right copy of \(j\) whenever \(ij\) is an edge.  Force any
one such pair into a matching.  After deleting the pair, the strict
inequality just proved implies Hall's condition on the remaining
vertices.  Average one perfect matching matrix for each forced pair
and symmetrize the average.  Every edge now has positive weight and every row sums to one.
\end{proof}

\section{The correction for arbitrary graphs}\label{sec:graphphase}

For graphs the leading correction is described by finitely many
polynomials.  The values at the ends and midpoint of a period
already have combinatorial interpretations.

\begin{theorem}\label{thm:graph}
For each fixed graph \(G\) there exist \(c>0\) and a continuous
\(1\)-periodic function \(\Phi_G\) such that, for \(t=\sqrt Q\),
\(\theta=\{t\}\) and \(\delta=\dist(t,\Z)\),
\begin{equation}\label{eq:firstgraph}
  1-\frac{M_G(Q)}{Q^\tau}
       =\frac{\Phi_G(\theta)}{t}+O_G(\delta/t^{1+c}).
\end{equation}
We have \(\Phi_G(0)=0,\ \Phi_G(1/2)=\tau-\alpha\).  On each
half period \(\Phi_G\) is concave and piecewise polynomial of degree
at most the maximum degree of \(G\), with the zero function for
an edgeless graph.
\end{theorem}

\begin{proof}
First let \(G\) be irreducible.  It satisfies \eqref{eq:balance}
by Lemma~\ref{lem:balanced}.  A vector in the kernel of \(P\)
changes sign on each edge and thus vanishes on an odd cycle,
hence everywhere.  Set \(\Phi_G(u)=\Gamma_1(-2u)\).
For \(b\) nearest to \(t\),
\[
       (b^2-Q)/b=-2(t-b)+O(\delta^2/t).
\]
Theorem~\ref{thm:main}, periodicity and Lipschitz continuity give
\eqref{eq:firstgraph} since \(2\tau=v\).
For general \(G\), sum the profiles of the irreducible components
in \eqref{eq:factor}.  Cross products contribute \(O_G(\delta^2/t^2)\).
At \(Q=a(a+1)\), \eqref{eq:consecutive} gives
\(M_G(Q)/Q^\tau=(a/(a+1))^{\tau-\alpha}\).  Let \(a\to\infty\)
to obtain the midpoint value.

It remains to prove the polynomial description on an irreducible
graph.  The links consist of singletons.
In \eqref{eq:charge} we have \(D_i(z)=-H(-z)\), with \(H\) as in
\eqref{eq:H}.  Thus \(\Phi_G(u)=vu-P_G(u)\) on an irreducible
graph, where
\begin{equation}\label{eq:opt}
 \begin{aligned}
 P_G(u)&=\max\sum_i\left(b_i+\prod_{j\sim i}y_{ij}\right),\\
 b_i&\in\Z,\quad 0\le y_{ij}\le1,\qquad
                b_i+b_j+y_{ij}+y_{ji}\le2u\quad(ij\in E).
 \end{aligned}
\end{equation}
Indeed, given \(p_{ij}=-z_{i,ij}\), use
\(b_i=\floor{\min_j p_{ij}}\) and \(y_{ij}=\min(1,p_{ij}-b_i)\).
Conversely use \(p_{ij}=b_i+y_{ij}\).  On \(0\le u\le1\), the offsets \(b_i\)
may be bounded in terms of the graph by \eqref{eq:budgetslack}.

Write \(2u=k+x\) with \(k=0,1\) and \(0<x<1\).
For fixed integers \(b_i\), on an edge \(ij\) put \(l=k-b_i-b_j\).
If \(l<0\) the choice is infeasible.  Otherwise one can maximize
successively over the two incidences of each edge, since the
objective is affine in this pair with nonnegative coefficients.
The choices needed are
\[
  \begin{array}{c|l}
    l & (y_{ij},y_{ji})\\ \hline
    0 &(x,0),\ (0,x)\\
    1 &(1,x),\ (x,1)\\
    \ge2 &(1,1).
  \end{array}
\]
Each resulting objective is an integer plus a sum of powers
\(x^j\), \(0\le j\le\max_i\deg(i)\).  Their finite maximum is convex
and piecewise polynomial.  By continuity the description extends
to each closed half interval, proving the asserted shape of \(\Phi_G\).
\end{proof}

In particular \(\Phi_G(\theta)\ge 2(\tau-\alpha)\delta\).
When \(\tau>\alpha\), \eqref{eq:firstgraph} gives a relative
estimate at every nonsquare budget.  For example, take a five-cycle with or without a chord.  Both graphs have \(\tau=5/2,\ \alpha=2\) and satisfy
\eqref{eq:strict}.  Their profiles have different left derivatives
at 1, since \eqref{eq:firstends} gives
\(\Phi_G(1-u)=(2m-v)u+o(u)\) on an irreducible graph.
The two slopes are \(-5\) and \(-7\).

\subsection{Affine families}
Return briefly to a general \(r\)-uniform hypergraph and its incidence
matrix \(P\).  For \(Q=p^n\) with \(p\) prime, identify the symbols with
\(\F_p^n\) and let \(M_{\mathcal H}^{\rm aff}\) denote the maximum
over affine subspaces.  This is the simultaneous success count
when a sender observing the tuple uses an affine message of length
\(n\) per edge and affine decoders reconstruct its coordinates.
Indeed correctness imposes affine equations.  Conversely transmit
affine coordinates on each projected subspace, extended to the
ambient space and padded with zeros.  Arbitrary maps give
\(M_{\mathcal H}\) by indexing the allowed patterns.

For uniformly distributed inputs the optimal success probability
is the corresponding count divided by \(Q^v\).

The base-\(p\) logarithm of \(M_{\mathcal H}^{\rm aff}\) is the
maximum of \(\sum_i l_i\) over integers \(0\le l_i\le n\) with
\(Pl\le n\mathbf1\).  Successive dimension increments in any
coordinate order satisfy these inequalities by rank submodularity,
and products of subspaces realize every feasible vector.
Under \eqref{eq:balance}, for \(n=ra+c,\ 0\le c<r\),
\begin{equation}\label{eq:afflimit}
 \lim_{a\to\infty}\log_p\frac{M_{\mathcal H}(p^n)}
                                   {M_{\mathcal H}^{\rm aff}(p,n)}
 =\frac{vc}{r}-\max\left\{\sum_i z_i:z\in\Z^V,\ Pz\le c\mathbf1\right\}.
\end{equation}
Indeed set \(l_i=a+z_i\).  The integer maximum is bounded by the
weights in \eqref{eq:balance}, and any optimizer eventually fits
the coordinate bounds.  Apply Theorem~\ref{thm:main}.
The limit is positive for \(c\ne0\), since equality would force
\(Pz=c\mathbf1\), hence \(z_i=c/r\).

For every graph the exact affine logarithm is
\begin{equation}\label{eq:affexact}
   \log_p M_G^{\rm aff}(p,n)
           =n\tau-\ind_{\{n\ {\rm odd}\}}(\tau-\alpha).
\end{equation}
To see this, use \eqref{eq:strip}, which preserves affinity in
both directions.  On an irreducible component put
\(S_j=\{i:l_i\ge j\}\).  The weights in Lemma~\ref{lem:balanced}
give \(\abs{N(S_j)}\ge\abs{S_j}\), and \(S_{n+1-j}\) avoids
\(N(S_j)\).  Sum over paired levels, using independence for an
unpaired middle level.  Equality uses \(l_i=\floor{n/2}\) plus
one on a maximum independent set for odd \(n\).  Thus the odd-length
limiting log ratio is exactly \(\Phi_G(1/2)\).

For example, take four binary blocks and one receiver per pair.
Here \(\tau=2,\ \alpha=1\).  At length three, Theorem~\ref{thm:clique}
gives 48 simultaneous successes among \(8^4\) equally likely inputs,
compared with 32 under affine maps.  As the odd length tends to
infinity the ratio tends to two.  The two counts coincide at
every even length.

\section{A bounded number of symbol classes}\label{sec:types}
At a vertex we may restrict attention to the symbols used there.
Call a partition of these symbols into classes compatible with
the relations \(R_{ij}\) if each relation is a union of products
of classes at its endpoints.  Tuples in the join are then counted
by choosing classes first and symbols second.

\begin{theorem}\label{thm:types}
For each fixed graph \(G\) there is a \(K=K(G)\) such that for
every \(Q\) a family attaining \(M_G(Q)\) is a join with compatible
partitions into at most \(K\) classes per vertex.  In particular,
an optimal construction has a description of \(O_G(\log(2Q))\)
bits, and \(M_G(Q)\) can be computed in time polynomial in \(Q\)
for fixed \(G\).
\end{theorem}

Consider an irreducible graph and an optimal down-set \(\A\).
Write \(L_{ij}=\pi_{ij}\A\), and let \(b\) be the nearest integer
to \(t=\sqrt Q\).  As in Theorem~\ref{thm:graph}, \eqref{eq:balance} holds.

Every symbol above \(b\) gives at least one exterior pair on each
incident edge.  Moreover, on \(ij\) the row of symbol \(b+h\)
has length \(O_G(t/h)\) for \(h>0\), by \eqref{eq:localization}
and monotonicity.

\subsection{A bound on the number of symbols}
We first rule out long sequences of thin slices.  This is the point
where both the product structure of the constraints and the minimum
degree enter.

\begin{lemma}\label{lem:width}
There is a constant \(C=C(G)\) such that every coordinate of an
optimal down-set uses at most \(a+C\) symbols.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:near}, the number of symbols at each vertex is
at most \(C_0t\), and every edge projection contains
\([w]^2\), where \(w=\lfloor t/2\rfloor\).  Indeed, a missing
point there would force order \(t^2\) missing points in \([b]^2\).
Fix a vertex \(i\) of degree \(d\ge2\) and put \(k=v-1-d\).
For a symbol used at \(i\) write \(u=(u_j:j\sim i)\) for the
lengths of the corresponding rows in the incident projections.
All entries are positive and the vectors decrease coordinatewise.
The slice has at most \((C_0t)^k\prod_j u_j\) tuples.

Consider rows \(u^1\ge\cdots\ge u^h\) with
\(\sum_l u^l_j\le w\) for every \(j\).  Replace them in the
incident relations by a single row of lengths \(\sum_l u^l_j\),
keeping the first symbol.  The edge budgets are unchanged.
Besides the old first slice we obtain at least
\begin{equation}\label{eq:merge}
 w^k\left(\prod_j\sum_{l=1}^h u^l_j-\prod_j u^1_j\right)
\end{equation}
tuples by using the newly available neighbor combinations and
choosing all other coordinates in \([w]\).  Every edge away from
\(i\) then sees a pair in \([w]^2\).  Optimality bounds
\eqref{eq:merge} by \((C_0t)^k\sum_{l=2}^h\prod_j u^l_j\).
We compare with all feasible families, so the modified relations
need not be down-sets.

Choose \(K\ge1\) so that \((C_0t/w)^k\le K\) for every vertex.
For two rows \(u\ge z\) that can be merged as above, we have
\(u_j\le K z_j\) at every neighbor.  In fact, since \(d\ge2\),
the difference of products contains \(u_j\prod_{l\ne j}z_l\).
Now fix \(h\) so large that \(h^2-1>K^{v+1}(h-1)\).
If \(h\) rows could be merged, put \(z=u^h\).  The difference
of products in \eqref{eq:merge} is at least
\((h^d-1)\prod_j z_j\), whereas
\(K\sum_{l=2}^h\prod_j u^l_j\le K^{d+1}(h-1)\prod_j z_j\).
This is a contradiction.  By the row estimate of
Lemma~\ref{lem:near}, all rows beyond \(b+C_1(G)\) have lengths
at most \(w/h\), so there are fewer than \(h\) such rows.
\end{proof}

\subsection{Moving missing pairs to a strip}
Write \(A=a-D\), with \(D\) a sufficiently large constant to be
chosen.  For an edge \(e=ij\), let
\[
    F_e=[A]^2\setminus L_{ij},\qquad H_e=\abs{F_e}.
\]
In this subsection \(H_e\) is a count of missing pairs.  Let
\(g_{ie}(r)\) denote the number of symbols in \([A]\) at \(j\)
which are missing when \(x_i=r\), also for \(r>A\).  The function
\(g_{ie}\) is nondecreasing.  We will use two bounds.  First, there
is a constant \(K\ge1\), independent of \(D\), such that
\(H_e\le KA\) for all sufficiently large \(Q\).  Second, given
\(L\) and \(\varepsilon>0\), we can take \(D>L\) large enough that
\begin{equation}\label{eq:dilute}
      g_{ie}(r)\le\varepsilon A
           \quad(r\le A+L,\ e\ni i).
\end{equation}
Indeed, the missing pairs in any such row repeat through row \(b\).
Both bounds follow from Lemma~\ref{lem:near}, since \(A\sim t\)
for fixed \(D\).

\begin{lemma}\label{lem:matching}
There are constants \(D=D(G)\) and \(K_1=K_1(G)\) such that the
edges with \(H_e>K_1\) form a matching.
\end{lemma}

\begin{proof}
Choose an integer \(L>2K+2\), then choose
\(\varepsilon<1/(8vm^2L)\), and finally fix \(D\) as in
\eqref{eq:dilute}.  In this proof two distinct edges are called
adjacent if they have a common endpoint.  Let \(\mathcal J\) be
a selection of edges.  Suppose that each unselected edge adjacent
to a selected edge has at most \(T\) missing pairs in the square,
where \(T\ge1\).  Write
\[
  U=\sum_{e\in\mathcal J}H_e,\qquad
  W=\sum_{\substack{\{e,f\}\subseteq\mathcal J\\ e,f\ {\rm adjacent}}}
                                      H_eH_f .
\]
We claim that
\begin{equation}\label{eq:exchange}
                       W\le C_2(G)(1+T)U .
\end{equation}

Fill the missing pairs of the selected edges in the square.  For
each such edge \(e=ij\) remove \(H_e\) allowed pairs from the two
strips where one coordinate is in \((A,A+L]\) and the other in
\([A]\).  Split the removals equally between the two ends, giving
the odd leftover, if any, to either end with equal probability.
At each end choose a uniform subset of the allowed pairs of the
specified size.  The choices for distinct edges are independent.
This is possible by \eqref{eq:dilute} and our choice of \(L\).
At end \(i\) the marginal probability of removing any allowed pair
in the strip is
\[
     p_{ie}=\frac{H_e}{2\sum_{\ell=1}^L(A-g_{ie}(A+\ell))}
                     \ge\frac{H_e}{2LA}.
\]
We use units of \(A^{v-2}\) tuples throughout the comparison.

\smallskip
\noindent\emph{Gain in the cube.}
For \(x\in[A]^V\) draw the selected edges on which the pair of \(x\)
was missing, and let \(n_1(x)\) count vertices of degree one in this
graph.  Put
\[
                  Y=\frac1{2A^{v-2}}\sum_{x\in[A]^V}n_1(x).
\]
If the drawn graph is nonempty, \(n_1(x)/2\le1\) unless it contains
two disjoint edges or three edges with a common endpoint.  In fact
a pairwise intersecting family of edges is a star or is contained
in a triangle.  This observation gives the lower bound
\begin{equation}\label{eq:exchange-gain}
        Y-vm\varepsilon\,W/A-O_G((1+T)U/A)
\end{equation}
for the gain.  Here are the intersection counts justifying the
bound.  Two disjoint missing edges contribute \(H_eH_f/A^2\),
at most \(KH_e/A\).  For a triple at \(i\), the contribution is
\[
 \frac1{A^2}\sum_{r\le A}g_{ie}(r)g_{if}(r)g_{ih}(r)
          \le\frac{\varepsilon H_eH_f}{A}.
\]
We may charge the excess by \(v\) and sum over at most \(m\)
choices of the third edge per adjacent pair.  A tuple blocked by
an unselected edge as well as a selected edge contributes no gain.
For adjacent such edges the overlap is at most \(H_e T/A\)
with \(e\) selected, and disjoint edges were already bounded.
Finally, an optimal family contains every tuple allowed by all of
its projections, so counting restored tuples suffices.

\smallskip
\noindent\emph{Loss in the strips.}
Fix \(i\) as the only vertex outside \([A]\), write
\(\mathcal J_i=\{e\in\mathcal J:e\ni i\}\), and ignore all edge
conditions not at \(i\).  The expected loss here is at most
\begin{equation}\label{eq:strip-pay}
 A\sum_{\ell=1}^L
   \prod_{f\ni i}\left(1-\frac{g_{if}(A+\ell)}{A}\right)
   \left(1-\prod_{e\in\mathcal J_i}(1-p_{ie})\right).
\end{equation}
The last parenthesis is at most
\[
       \sum_{e\in\mathcal J_i}p_{ie}
        -\frac{2}{m}\sum_{\{e,f\}\subseteq\mathcal J_i}p_{ie}p_{if}.
\]
Indeed, if \(z\le m\) deletions occur then
\(z-\ind_{\{z>0\}}\ge(2/m)\binom z2\).
The first product in \eqref{eq:strip-pay} is at least \(1/2\).
Thus the subtracted terms save at least \(W/(4mLA)\) after
summing over all \(i\).

The linear terms cost at most \(Y\).  To see this for a fixed
incidence \(i,e\), retain the factor for \(e\).  The identity
\(\sum_\ell p_{ie}(A-g_{ie}(A+\ell))=H_e/2\) distributes this
mass equally over the missing pairs of \(e\) in the square.
For every \(r\le A\), monotonicity gives
\(g_{if}(A+\ell)\ge g_{if}(r)\) on every other incident edge.
Consequently the term is bounded by
\[
        \frac12\sum_{r\le A}g_{ie}(r)
             \prod_{f\in\mathcal J_i\setminus\{e\}}
                   \left(1-\frac{g_{if}(r)}{A}\right).
\]
This counts precisely the half contribution to \(Y\) of tuples
whose unique drawn edge at \(i\) is \(e\).
Tuples with two or more coordinates outside \([A]\) cost at most
\(O_G(U/A)\) in our units.  For each removed pair one additional
coordinate must lie in an interval of length \(O_G(1)\), by
Lemma~\ref{lem:width}.

Combining these bounds with \eqref{eq:exchange-gain}, the expected
net gain is at least
\[
        W/(8mLA)-O_G((1+T)U/A).
\]
It cannot be positive.  This proves \eqref{eq:exchange}.

\smallskip
\noindent\emph{Separation of sizes.}
Take \(R>4C_2(G)+1\).  Some interval \((T,RT]\) with
\(T\in\{1,R,\ldots,R^m\}\) contains none of the \(m\) numbers \(H_e\).
Select all edges of size greater than \(RT\) that are adjacent to
another such edge.  This selection meets the hypothesis of
\eqref{eq:exchange}.  If nonempty, it has \(2W>RTU\), contradicting
that inequality.  Thus the edges with \(H_e>R^{m+1}\) form a matching.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:types}}
Increase \(D\) by \(\lceil K_1\rceil\) in Lemma~\ref{lem:matching}
and put \(A=a-D\) for the new value.  On each edge outside the
matching, \([A]^2\) is now full.  A missing pair would have forced
more than \(K_1\) missing pairs in the former square.  All symbols
larger than \(A\) lie in an interval of bounded length by
Lemma~\ref{lem:width}.

Partition the symbols at each vertex as follows.  Keep each symbol
above \(A\) as a singleton.  Split \([A]\) into intervals at the
ends of the initial segments allowed by those singletons at all
neighbors across edges outside the matching.  The number of parts
is bounded in terms of \(G\) alone.  Each nonmatching relation is
constant on every product of two parts.

On a matching edge, record just the number of allowed pairs in
each product of two parts.  These numbers suffice to count the
tuples.  For each compatible choice of one part per vertex,
multiply the recorded counts on matching edges by the part sizes
at unmatched vertices.  Summing gives the total, since the matching
edges have disjoint endpoints.  We may therefore replace the
allowed pairs in each such cell by a lexicographic initial segment
of the same size.  This is a union of at most two rectangles.
Refining the partitions at all rectangle endpoints still gives
a bounded number of parts, and now \emph{every} edge relation is
constant on each product of parts.

This proves the assertion on irreducible graphs for large \(Q\).
Finitely many smaller alphabets are absorbed into the bound by using
singletons.  The free and fixed coordinates of \eqref{eq:strip}
require only one used part each, so \eqref{eq:factor} gives the
result for all graphs.

For a bound of \(K\) parts per vertex, enumerate the zero-one
matrices on pairs of parts and the integer part sizes from \(0\)
to \(Q\), checking the vertex and edge budgets.  The sum over
assignments of parts uses only \(O_G(1)\) operations on integers
of \(O_G(\log(2Q))\) bits.  There are at most
\(2^{mK^2}(Q+1)^{vK}\) candidates.  This gives a polynomial
bound in the \emph{value} of \(Q\) for each fixed graph, and an
optimal construction described by \(O_G(\log(2Q))\) bits.

\section{Exact formulas on both sides of a square}\label{sec:polynomial}
\begin{theorem}\label{thm:windows}
For each fixed graph \(G\) there exist \(\eta>0\), an integer
\(s_0\ge1\), and two finite lists of polynomials in \(\Z[b,s]\).
For all sufficiently large \(b\), their respective maxima give
\(M_G(b^2+s)\) for \(1\le s\le\eta b\) and \(M_G(b^2-s)\) for
\(s_0\le s\le\eta b\).  For each fixed \(c\in\Z\),
\(M_G(b^2+c)\) is eventually a monic polynomial in \(b\) of
degree \(2\tau\).
\end{theorem}

We prove the explicit formulas \eqref{eq:plus-full} and
\eqref{eq:minus-full} for irreducible graphs, which suffice
by \eqref{eq:factor}.  In this section \(s>0\) on both sides
of the square.  We may decrease \(\eta\) and increase the lower
bound on \(b\) a finite number of times.

\subsection{Above the square}
We first show that one extra symbol per vertex suffices.  An edge
cannot allow two extra symbols together, since \(Q<(b+1)^2\).
At a vertex \(i\), let \(u^1\ge\cdots\ge u^h\) be the positive row
vectors for its symbols above \(b\), as in the proof of
Lemma~\ref{lem:width}.  Each entry of their sum is at most \(s\).
If \(h\ge2\), merge all of them.  The argument of \eqref{eq:merge}
now works with \(w=b\), by Lemma~\ref{lem:core}.  Since
\(d=\deg(i)\ge2\),
\[
   \prod_j\sum_{l=1}^h u^l_j-\prod_j u^1_j
       \ge (2^d-1)\sum_{l=2}^h\prod_j u^l_j .
\]
Indeed, on adding \(u^l\) to the preceding sum, each mixed product
is at least \(\prod_j u^l_j\).  Each coordinate uses at most
\(b+s\) symbols.  Since \((1+\eta)^v<3\) for small \(\eta\), the
gain strictly exceeds the loss.  Thus \(h\le1\).

Write \(s q_{ij}\) for the number of symbols allowed at \(j\) with
the extra symbol at \(i\).  These are initial segments, possibly
empty.  Any unused edge budget can be filled so that
\[
          q_{ij}+q_{ji}=1,\qquad q_{ij}\in\{0,1/s,\ldots,1\}.
\]
The positions of the extra symbols form an independent set \(S\).
Writing \(x=s/b\), the number of tuples outside the cube, divided by
\(b^{v-1}\), is maximized by maximizing
\begin{equation}\label{eq:above-obj}
  F(q)=\sum_{\substack{\varnothing\ne S\subseteq V\\ S\ {\rm independent}}}
      b^{1-\abs S}x^{\abs{N(S)}}
            \prod_{j\in N(S)} \min_{i\in S:\,i\sim j}q_{ij}.
\end{equation}
Conversely every such array gives a feasible family.  The minima
record the intersection of several initial segments at a common
neighbor.

\begin{lemma}\label{lem:above}
For \(1\le s\le\eta b\), \eqref{eq:above-obj} has a zero-one
maximizer.
\end{lemma}
\begin{proof}
Choose a maximizer with the fewest fractional edges.
For \(e=ij\) put
\[
        A_{i,e}=x^{\deg(i)}\prod_{l\sim i,\ l\ne j}q_{il},
                       \qquad \rho=2^v/b .
\]
Increasing \(q_{ij}\) by \(h\) increases the sum over sets containing
\(i\) by an amount between \(h A_{i,e}\) and
\(h(1+\rho)A_{i,e}\).  The singleton gives the lower bound.
For any larger set containing \(i\), only one minimum changes,
by at most \(h\).  All other factors at neighbors of \(i\) are
bounded by their corresponding \(q_{il}\), and the remaining
factors are at most 1.  Also \(x^{\abs{N(S)}}\le x^{\deg(i)}\).
The same bounds hold for the magnitude of a decrease.

At a fractional edge, comparison in both directions gives
\begin{equation}\label{eq:slopes-both}
     A_{j,e}\le(1+\rho)A_{i,e},\qquad
     A_{i,e}\le(1+\rho)A_{j,e}.
\end{equation}
Both quantities are positive, since otherwise rounding the edge
would have no cost.  Suppose two fractional edges \(e=ij\) and
\(f=ik\) meet.  Write \(p=q_{ij}\), \(q'=q_{ik}\) and
\(A=x^{\deg(i)}\prod_{l\sim i,\ l\notin\{j,k\}}q_{il}>0\).
Set both \(p,q'\) to 1.  The singleton at \(i\) gains
\(A(1-pq')\).  The loss from the other end of each edge can
be bounded in succession using \eqref{eq:slopes-both}.  The
singleton slopes at \(j,k\) do not change when the other edge is
adjusted.  The net gain is at least
\[
 A\left[(1-p)(1-q')
   -\big((1+\rho)^2-1\big)\big((1-p)q'+(1-q')p\big)\right].
\]
The gain is positive since both \(p/(1-p)\) and \(q'/(1-q')\)
are at most \(s\), and \(2s((1+\rho)^2-1)<1\) for our choice
of \(\eta\) and large \(b\).

The fractional edges therefore form a matching.  In each minimum
involving one of their incidences all the other entries are zero
or one.  Moreover, an independent set cannot contain both ends of
an edge.  Thus the objective is affine in each remaining fractional
edge separately, and we can round it.  Minimality finishes the proof.
\end{proof}

With zero-one entries, the vertices having all their incidences
equal to one form an independent set \(I\), and the nonzero terms
of \eqref{eq:above-obj} correspond exactly to the nonempty subsets
of \(I\).  Conversely we may favor any independent set on all its
incident edges.  Including the cube gives
\begin{equation}\label{eq:plus-full}
  M_G(b^2+s)=\max_{I\ {\rm independent}}
     \sum_{S\subseteq I} b^{v-\abs S-\abs{N(S)}}s^{\abs{N(S)}} .
\end{equation}

\subsection{Below the square}
By Lemma~\ref{lem:core}, the alphabet is now \([b]\) at each
vertex and every edge omits exactly \(s\) pairs.  Reverse the order
on each alphabet.  The forbidden pairs on each edge form a down-set
\(F_e\) of size \(s\).  A \emph{hook} is a down-set contained in the
union of the first row and the first column.  A hook contained in
just one of them will be called a full row or a full column, referring
to the \(s\) positions it occupies.

\begin{lemma}\label{lem:hook}
For some \(s_0=s_0(G)\) and \(\eta=\eta(G)>0\), if
\(s_0\le s\le\eta b\), there is an optimal family for which
all the \(F_e\) are hooks.
\end{lemma}
\begin{proof}
Otherwise there is a sequence of counterexamples with
\(s\to\infty\) and \(s/b\to0\).  Take optimal down-sets along
this sequence.  For \(e\ni i\) write
\[
 u_{ie}(h)=\frac1s\,\#\{\text{pairs of }F_e\text{ with coordinate }i
                                           \text{ equal to }h\}.
\]
These nonincreasing sequences sum to 1.  Passing to a subsequence,
assume they converge at every fixed \(h\), with limits \(z_{ie}(h)\).
Put \(p_{ie}=\sum_{h\ge1} z_{ie}(h)\).  For \(e=ij\),
\begin{equation}\label{eq:split}
               p_{ie}+p_{je}\le1.
\end{equation}
Indeed the first \(k\) rows and the first \(k\) columns intersect
in at most \(k^2\) positions.  Take the limit first along the
sequence and then in \(k\).

\smallskip
\noindent\emph{The limiting optimization.}
For an orientation \(\omega\) let \(d_i^-(\omega)\) be its indegrees
and put \(T_*=\max_\omega\sum_i\binom{d_i^-(\omega)}2\).
We claim that
\begin{equation}\label{eq:squeeze}
 T_*\le
 \sum_i\sum_{\{e,f\}\subseteq E_i}\sum_{h\ge1} z_{ie}(h)z_{if}(h)
 \le\sum_i\sum_{\{e,f\}\subseteq E_i} p_{ie}p_{if}
 \le T_* ,
\end{equation}
where \(E_i\) is the set of edges incident to \(i\).
For the first inequality, measure the savings from the union bound
on the number of excluded tuples.  Orient every edge toward the
end on which its forbidden pairs have coordinate 1, using all \(s\)
positions in that row.  At vertex \(i\) the union of the forbidden
events so assigned has size
\[
            b^{v-1}\big(1-(1-s/b)^{d_i^-(\omega)}\big).
\]
Summing gives a feasible construction with savings at least
\((T_*-O_G(s/b))s^2 b^{v-3}\) from the bound \(ms b^{v-2}\)
on exclusions.  On the other hand, savings for any family are
bounded by the sum of pairwise intersections.  Disjoint edges
contribute \(O_G(s^2 b^{v-4})\) in total.  Two edges at \(i\)
contribute \(s^2 b^{v-3}\sum_h u_{ie}(h)u_{if}(h)\).
Since \(u_{ie}(h)\le1/h\), we may take the limit in this sum.
This proves the first inequality.  The second follows by multiplying
sums.  For the last, independently assign each edge \(ij\) to
end \(i\) or \(j\) with probabilities \(p_{ie},p_{je}\),
leaving it unassigned with the remaining probability.  The expected
number of pairs assigned to the same vertex cannot exceed \(T_*\),
as any partial orientation can be completed.

Equality in the middle of \eqref{eq:squeeze} implies that whenever
two incidences at \(i\) have positive limiting mass, both sequences
of limits are supported at \(h=1\).  Indeed all cross products
with different indices vanish, and the sequences are nonincreasing.
For \(e=ij\) put
\[
       a_{ie}=\sum_{f\in E_i\setminus\{e\}}p_{if},\qquad
       a_e=\max(a_{ie},a_{je}).
\]
With all other edges fixed, the last objective in
\eqref{eq:squeeze} depends on \(e\) through
\(a_{ie}p_{ie}+a_{je}p_{je}\).
Thus if \(a_e>0\), all its mass is assigned and each end of positive
mass has coefficient \(a_e\).

\smallskip
\noindent\emph{From limits to exact hooks.}
Suppose \(a_e>0\), and choose \(i\) with \(p_{ie}>0\).
All other positive incidences there are concentrated at 1.
Condition on the pair at \(e\), using independent uniform symbols
elsewhere, and let \(W_e(h,l)\) be the probability that some
\emph{other} edge is violated.  With \(h=1\) the violations at
the other edges of \(i\) alone give, uniformly in \(l\),
\[
             W_e(1,l)\ge (a_e-o(1))\,s/b .
\]
This follows by expanding the product of the conditional success
probabilities at the distinct neighbors of \(i\) other than \(j\).
For \(h,l\ge2\), the corresponding incidences at \(i\) contribute
\(o(s/b)\).  Those at \(j\) contribute at most
\((a_{je}/2+o(1))s/b\), since \(z_{jf}(2)\le p_{jf}/2\).
All nonincident edges contribute \(O_G(s/b^2)\) by the union
bound.  Hence
\[
             W_e(h,l)\le(a_e/2+o(1))\,s/b
                              \quad(h,l\ge2).
\]
A forbidden pair off both axes could be exchanged for an allowed
pair in the first row, strictly increasing the count.  Such an
allowed pair exists since \(s<b\).  Thus, eventually, every edge
with \(a_e>0\) already has a hook.

The edges with \(a_e=0\) form a matching.  If two met at \(i\),
their incidences at \(i\) and all their coefficients would be
zero.  Assigning both to \(i\) would strictly improve the last
objective in \eqref{eq:squeeze}.  Fix one such edge \(ij\).
Every other edge at \(i\) or \(j\) has a hook, with its limiting
mass entirely at the opposite end.  Its arm there has length
\(s-o(s)\), by concentration at 1.  In particular, for each
endpoint \(i\) of \(e\), there exists \(c_i=s-o(s)\) such that
on \(2\le h\le c_i\) the constraints at the other edges of \(i\)
are identical.  They each exclude just symbol 1 at the other end.

The function \(W_e\) is nonincreasing in both arguments.
Every position in the first row through column \(c_j\) or in the
first column through row \(c_i\) has value at least \(W_e(2,2)\).
There are \(c_i+c_j-1\ge s\) such positions for large \(s\).
Therefore the \(s\) positions of greatest weight may be chosen on
the two axes, resolving ties toward the origin.  Forbidding them
does not decrease the count, since the cost per forbidden pair is
\(b^{v-2}(1-W_e)\).  The replacements on these matching edges
can be done successively, as the incident hooks used above remain
unchanged.  This contradicts the choice of counterexamples.
\end{proof}

\subsection{Rounding the two arms}
It remains to replace each hook by one row or one column.
Simply orienting the edges independently can lose tuples, since
a neighborhood can see several overlapping intervals.  We correlate
the orientations at a randomly selected end of each edge.

\begin{lemma}\label{lem:star}
If \(s\ge4\), \(s/b\) is sufficiently small in terms of \(G\), and
\(b\) is sufficiently large, then every system of hooks of size \(s\)
can be replaced, without decreasing the count, by a system in which
each hook is a single row or a single column.
\end{lemma}

\begin{proof}
Let \(T=s-1\).  On \(e=ij\) write the arm at \(i\), where
\(x_i=1\), as having length \(1+Tq_{ie}\).  Then
\(q_{ie}+q_{je}=1\) since the arms share one pair.
The set \(S\) of coordinates equal to 1 is independent, so the
count is
\begin{equation}\label{eq:hookscore}
      \sum_{S\ {\rm independent}}\prod_{j\notin S}
             \left(b-1-T\max_{i\in S:\,ij\in E}q_{i,ij}\right)
\end{equation}
with empty maximum zero.  For two edges at a common vertex put
\[
      D_{i;ef}=\min(q_{ie},q_{if})-q_{ie}q_{if},\qquad
      D_*=\sum_i\sum_{\{e,f\}\subseteq E_i}D_{i;ef}.
\]

Give the vertices independent continuous random priorities.  Also
give them independent uniform numbers \(U_i\) in \([0,1]\),
independently of the priorities.  On each edge \(e=ij\), let the
higher-priority endpoint, say \(i\), make the choice
\[
       Z_{ie}=\ind_{\{U_i\le q_{ie}\}},\qquad Z_{je}=1-Z_{ie}.
\]
These zero-one variables specify single rows and columns.
Even conditional on the priorities, their means are the original
\(q_{ie}\).  Two edges at \(i\) use the same uniform number precisely
when \(i\) has highest priority among their three vertices.
It follows that
\begin{equation}\label{eq:cov}
              {\rm Cov}(Z_{ie},Z_{if})=D_{i;ef}/3 .
\end{equation}

For a fixed independent set \(S\), condition on the priorities.
The factors in its summand in \eqref{eq:hookscore} after rounding
are nonnegative nondecreasing functions of the independent variables
\(U_i\) for \(i\in S\) and \(1-U_j\) for \(j\notin S\).
Thus the expected product is at least the product of the means.
This elementary association inequality follows in one variable by
averaging \((f(u)-f(v))(g(u)-g(v))\ge0\) over two independent copies.
Conditioning proves it by induction in the number of variables, and
iteration gives any number of factors.

For \(S=\{i\}\), expand each incident factor as
\((b-s)+T(1-Z_{ie})\).  Association gives a nonnegative expected
gain on every product term.  Keeping just the gains on terms
of degree two and using \eqref{eq:cov} shows that all singletons
together gain at least
\begin{equation}\label{eq:round-gain}
                \tfrac13 T^2 (b-s)^{v-3}D_* .
\end{equation}
Here the nonneighbor factors \(b-1\) have been bounded below by \(b-s\).

For \(\abs S\ge2\), consider a factor at \(j\notin S\).
The conditional mean of the maximum is at least the old maximum.
Take an edge attaining the old maximum.  The increase is bounded by
the sum, over other edges in that maximum, of the probabilities
that they round to 1 while the chosen edge rounds to 0.
After averaging over priorities, each such probability equals
\(2D_{j;ef}/3\), by \eqref{eq:cov} and
\(D(p,q)=D(1-p,1-q)\) for \(D(p,q)=\min(p,q)-pq\).
Apply the product-of-means bound before averaging, and telescope
the decrease in the product, bounding each unaffected factor by \(b\).
A given pair of edges at \(j\) contributes only when the other
two ends belong to \(S\).  Summing over all choices of the remaining
vertices of \(S\), the total possible loss is at most
\[
       \tfrac23 T D_* \sum_{r=0}^{v-3}\binom{v-3}{r}b^{v-3-r}
                      =\tfrac23 T (b+1)^{v-3}D_* .
\]
This is bounded by \eqref{eq:round-gain} as soon as
\(T(b-s)^{v-3}\ge2(b+1)^{v-3}\), which holds uniformly for
\(T\ge3\) in the stated range.  Some realization of the priorities
and uniforms achieves at least the original count.
\end{proof}

Direct an edge toward the endpoint at which its forbidden pairs
all have symbol 1.  For an independent set \(S\) put
\[
   N_\omega(S)=\{j\notin S:\text{ an edge is directed from }j
                                             \text{ to a vertex of }S\}.
\]
The last two lemmas and \eqref{eq:hookscore} give, after increasing
\(s_0\) and reducing \(\eta\) if necessary,
\begin{equation}\label{eq:minus-full}
 M_G(b^2-s)=\max_\omega\sum_{S\ {\rm independent}}
      (b-1)^{v-\abs S-\abs{N_\omega(S)}}(b-s)^{\abs{N_\omega(S)}}
                  \quad(s_0\le s\le\eta b).
\end{equation}

\subsection{The remaining offsets and general graphs}
Corollary~\ref{cor:poly} gives the remaining fixed offsets
\(1\le s<s_0\).  For \(s=1\) below the square, \eqref{eq:ind}
uses the independence polynomial \cite{GH}.  For \(s=1\) above,
\eqref{eq:plus-full} maximizes over one independent set and
its subsets.

Apply \eqref{eq:factor} to an arbitrary graph, taking the smallest
of the component constants \(\eta\) and the largest of the thresholds
\(s_0\).  The free factor contributes \((b^2\pm s)^l\).
Products of independent maxima are maxima over the product lists,
as all counts are nonnegative.  This proves
Theorem~\ref{thm:windows}.  For each fixed integer \(c\) it also
gives a monic polynomial of degree \(2\tau\) for \(M_G(b^2+c)\)
for large \(b\), by eventual ordering and \(M_G(Q)\sim Q^\tau\).

\section{The sharp graph remainder}\label{sec:sharper}

\begin{theorem}\label{thm:graphsharp}
For every fixed graph \(G\), Theorem~\ref{thm:graph} holds
with \(c=1\).  The error order \(\delta/t^2\) cannot be improved
in general.
\end{theorem}

We first work with an irreducible graph and the notation
of \eqref{eq:opt}.

\subsection{A fixed inner cube}
Let \(A=a-D\) as in the proof of Theorem~\ref{thm:types}, after
the final enlargement of the constant \(D\).  The number of symbols
above \(A\) is bounded at every vertex.  Write
\(h_e=\abs{[A]^2\setminus L_e}/A=O(1)\). Its support is a matching.
Counting by the number of coordinates outside \([A]\) gives
\begin{equation}\label{eq:oneslice}
 M_G(Q)\le A^v+A^{v-1}\left(\sum_i H(p_i)-\sum_e h_e\right)
                                    +O(t^{v-2}),
\end{equation}
where \(p_{ij}\) is the number of pairs on \(ij\) with
\(x_i>A,\ x_j\le A\), divided by \(A\).
Indeed missing pairs inside the cube occur on disjoint edges, so
their pairwise overlaps cost \(O(t^{v-2})\) in total.
With just coordinate \(i\) outside, apply \eqref{eq:product}
to the row lengths divided by \(A\), ignoring edges away from \(i\).
Two or more outside coordinates give only \(O(t^{v-2})\) tuples.

Counting the two strips at an edge gives
\[
      p_{ij}+p_{ji}\le 2(D+\theta)+h_e+(D+\theta)^2/A.
\]
Trim the last two terms of excess.  The Lipschitz constant one
of \(H\) pays for the term \(h_e\) by its deduction in
\eqref{eq:oneslice}.  By integer translation of \(H\), the
remaining maximum of the sum is at most \(vD+P_G(\theta)\).
Thus
\[
 M_G(Q)\le A^v+A^{v-1}\big(vD+P_G(\theta)\big)+O(t^{v-2}).
\]
The reverse bound follows directly from \eqref{eq:opt}.
Increase \(D\) if necessary so \(D+b_i\ge0\) for a maximizer.
On each edge allow \([A]^2\), then \(D+b_i\) extra rows of
length \(A\) and one more of length \(\floor{Ay_{ij}}\), and
symmetrically for the columns.  This uses at most
\(A^2+2A(D+\theta)\le Q\) pairs.  Count just the inner cube
and tuples with one exterior coordinate.  Rounding the last
row costs \(O(t^{v-2})\) tuples.  We have proved
\begin{equation}\label{eq:coarsegraph}
           t(1-M_G(Q)/t^v)=\Phi_G(\theta)+O(1/t).
\end{equation}

\subsection{A relative estimate at the endpoints}
We refine \eqref{eq:coarsegraph} when \(t\) is close to the nearest
integer \(b\).  At \(Q=b^2+s\), \(1\le s\le\eta b\), put \(x=s/b\).
In \eqref{eq:plus-full} the singleton terms contribute
\(b^{v-1}\sum_{i\in I}x^{\deg(i)}\).  Larger subsets contribute
only \(O(x^2 b^{v-2})\) since the minimum degree is two.
As \(x=2\delta+\delta^2/b\), we get
\begin{equation}\label{eq:upnear}
 t(1-M_G(Q)/t^v)=
    v\delta-\max_{I\ {\rm independent}}\sum_{i\in I}(2\delta)^{\deg(i)}
                                          +O(\delta^2/t).
\end{equation}
At \(Q=b^2-s\), \(s_0\le s\le\eta b\), group the forbidden
events by the endpoint having symbol 1 in \eqref{eq:minus-full}.
At a vertex \(i\) their union has size
\(b^{v-1}(1-(1-x)^{d_i^-(\omega)})\).
For two such vertices to contribute simultaneously, both symbols
must be 1 and at least one further neighbor must use a symbol in
\([s]\), since their joining edge can point only one way.
The overlap is \(O(xb^{v-2})\).  Using
\(x=2\delta-\delta^2/b\) gives
\begin{equation}\label{eq:downnear}
 t(1-M_G(Q)/t^v)=
   \min_\omega\sum_i\big(1-(1-2\delta)^{d_i^-(\omega)}\big)
                    -v\delta+O(\delta/t).
\end{equation}
For bounded \(1\le s<s_0\), two distinct edges have overlapping
exclusions of size at most \(s^2 b^{v-3}\) by
Lemma~\ref{lem:core}.  Hence the exact count is
\(b^v-msb^{v-2}+O_G(s^2 b^{v-3})\).  Expanding the right side
shows that \eqref{eq:downnear} holds also in this range.

Every \(u\in[0,1)\) is a limit of fractional parts of square roots
of integers, for example along \(Q=\floor{(n+u)^2}\).
By \eqref{eq:coarsegraph} and continuity, the main terms in
\eqref{eq:upnear} and \eqref{eq:downnear} are exactly
\(\Phi_G(\delta)\) and \(\Phi_G(1-\delta)\) in a fixed neighborhood
of the respective endpoints.  Away from those neighborhoods
\eqref{eq:coarsegraph} suffices.  We have proved
\begin{equation}\label{eq:sharpgraph}
          1-\frac{M_G(Q)}{Q^\tau}
                =\frac{\Phi_G(\theta)}{t}
                            +O_G\left(\frac{\delta}{t^2}\right).
\end{equation}
This extends by \eqref{eq:factor} to every graph, since cross terms
are \(O_G(\delta^2/t^2)\).

The order of the error in \eqref{eq:sharpgraph} cannot in general
be improved.  For \(K_3\), \eqref{eq:clique} gives
\(\Phi_{K_3}(u)=3u-4u^2\) for \(0\le u\le1/2\), by the same
limiting argument.  Along \(Q=a(a+1)\),
\[
 t^2\left(1-\frac{M_{K_3}(Q)}{t^3}
                      -\frac{\Phi_{K_3}(\theta)}{t}\right)
      =t(\theta-\Phi_{K_3}(\theta))
      =-2t\theta^3/a\longrightarrow-1/4.
\]
This completes the proof of Theorem~\ref{thm:graphsharp}.

\section{Further questions}\label{sec:questions}

The formula for four columns suggests a question in every dimension
\(d\ge5\).  In \eqref{eq:recursion}, do two exterior directions
always suffice?  Even when the leading gain is attained by one
direction, its integer correction can require a second.
Below a power, Theorem~\ref{thm:free-lines} reaches the first
transition \(s=b\).  The next interval calls for a sharp bound on
unions of more than \(b\) lines per direction.

A different issue is the rank condition in \eqref{eq:balance}.
When the incidence matrix has a kernel, a box attaining the
fractional bound can have unequal side lengths.  Describing
rounding in the presence of this freedom would extend
Theorem~\ref{thm:main} beyond its present range.

\clearpage
\section*{Disclosure of AI assistance}
OpenAI Codex was used extensively to formulate the results, develop
the mathematical constructions and proofs throughout the paper,
draft and revise the text, locate and check references, and write
and run finite computations.  This includes the allocation on links,
the connection with designs, the exterior inequality and the
arguments for lines and graphs.  The finite check for the four-column
formula is given in full in Lemma~\ref{lem:prices}.


\begin{thebibliography}{99}

\bibitem{AGM}
A.~Atserias, M.~Grohe, and D.~Marx,
\doilink{10.1137/110859440}{Size bounds and query plans for relational joins},
\emph{SIAM J. Comput.} \textbf{42} (2013), 1737--1767.

\bibitem{Berge}
C.~Berge,
\doilink{10.1016/S0167-5060(08)70493-X}{Regularisable graphs},
\emph{Ann. Discrete Math.} \textbf{3} (1978), 11--19.

\bibitem{BCR}
J.~Bochnak, M.~Coste, and M.-F.~Roy,
\doilink{10.1007/978-3-662-03718-8}{\emph{Real Algebraic Geometry}},
Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~36,
Springer, Berlin, 1998.

\bibitem{BT}
B.~Bollob\'as and A.~Thomason,
\doilink{10.1112/blms/27.5.417}{Projections of bodies and hereditary properties of hypergraphs},
\emph{Bull. London Math. Soc.} \textbf{27} (1995), 417--424.

\bibitem{Brown}
R.~B.~Brown,
\doilink{10.1016/0097-3165(75)90097-7}{A new nonextensible \((16,24,9,6,3)\)-design},
\emph{J. Combin. Theory Ser. A} \textbf{19} (1975), 115--116.

\bibitem{CFGS}
F.~R.~K.~Chung, R.~L.~Graham, P.~Frankl, and J.~B.~Shearer,
\doilink{10.1016/0097-3165(86)90019-1}{Some intersection theorems for ordered sets and graphs},
\emph{J. Combin. Theory Ser. A} \textbf{43} (1986), 23--37.

\bibitem{Edmonds}
J.~Edmonds,
\doilink{10.6028/jres.069B.013}{Maximum matching and a polyhedron with 0,1-vertices},
\emph{J. Res. Nat. Bur. Standards Sect. B} \textbf{69B} (1965), 125--130.

\bibitem{EFKY}
D.~Ellis, E.~Friedgut, G.~Kindler, and A.~Yehudayoff,
\doilink{10.19086/da.784}{Geometric stability via information theory},
\emph{Discrete Anal.} (2016), Paper No.~10, 28~pp.

\bibitem{Finner}
H.~Finner,
\doilink{10.1214/aop/1176989534}{A generalization of H\"older's inequality and some probability inequalities},
\emph{Ann. Probab.} \textbf{20} (1992), 1893--1901.

\bibitem{FFK}
P.~Frankl, Z.~F\"uredi, and G.~Kalai,
\doilink{10.7146/math.scand.a-12231}{Shadows of colored complexes},
\emph{Math. Scand.} \textbf{63} (1988), 169--178.

\bibitem{Froh}
A.~Frohmader,
\doilink{10.37236/20}{Flag \(f\)-vectors of three-colored complexes},
\emph{Electron. J. Combin.} \textbf{19} (2012), no.~1, Paper~13.

\bibitem{GJ}
J.~E.~Graver and W.~B.~Jurkat,
\doilink{10.1016/0097-3165(73)90037-X}{The module structure of integral designs},
\emph{J. Combin. Theory Ser. A} \textbf{15} (1973), 75--90.

\bibitem{GH}
I.~Gutman and F.~Harary,
\href{https://combinatorialpress.com/um/vol24/}{Generalizations of the matching polynomial},
\emph{Utilitas Math.} \textbf{24} (1983), 97--106.

\bibitem{Hall}
P.~Hall,
\doilink{10.1112/jlms/s1-10.37.26}{On representatives of subsets},
\emph{J. London Math. Soc.} \textbf{10} (1935), 26--30.

\bibitem{Larson}
C.~E.~Larson,
\doilink{10.1016/j.ejc.2010.10.004}{The critical independence number and an independence decomposition},
\emph{European J. Combin.} \textbf{32} (2011), 294--300.

\bibitem{LR}
V.~F.~Lev and M.~Rudnev,
\doilink{10.1007/s00454-018-9975-2}{Minimising the sum of projections of a finite set},
\emph{Discrete Comput. Geom.} \textbf{60} (2018), 493--511.

\bibitem{LW}
L.~H.~Loomis and H.~Whitney,
\doilink{10.1090/S0002-9904-1949-09320-5}{An inequality related to the isoperimetric inequality},
\emph{Bull. Amer. Math. Soc.} \textbf{55} (1949), 961--962.
\bibitem{Wilson}
R.~M.~Wilson,
\doilink{10.1016/S0195-6698(13)80046-7}{A diagonal form for the incidence matrices of \(t\)-subsets vs.\ \(k\)-subsets},
\emph{European J. Combin.} \textbf{11} (1990), 609--615.

\end{thebibliography}
\end{document}